\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\LL}{\Lambda}
\newcommand{\disk}{\mathbb{D}}
\newcommand{\nc}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lk}{\sim_{\mathrm{loc}}}

\begin{document}
\hypersetup{pdftitle={Alexander-one disk families under arbitrary local knotting},pdfauthor={Fereydoun Memarzanjany}}
\title[Alexander-one disk families under local knotting]{Alexander-one disk families under arbitrary local knotting}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}
\begin{abstract}
For a satellite slice disk inserted along an infinite-order element of the derived group of a homotopy-ribbon disk, we recover the exterior group with its boundary image after arbitrary interior local knotting. On one nontrivial ribbon knot of Alexander polynomial one we construct two infinite families of smooth disks. They remain pairwise inequivalent under topological pair homeomorphisms after independent local sums, even allowing boundary motion. None is locally equivalent to a locally flat homotopy-ribbon disk. Their boundary kernels and extendible finite and finite-dimensional linear boundary representations agree with the seed's. Odd-prime twist spins preserve homology for axis-trivial systems but fail for the regular group-ring pullback. Binary-icosahedral sums preserve homology for every system pulled back from the seed. Assuming an effective piecewise-linear sphere dichotomy, several recognition problems for a supplied disk with fixed boundary are undecidable.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $B^4$ denote the standard oriented four-ball with boundary $S^3=\partial B^4$, and let $D\subset B^4$ be a proper slice disk with classical knot boundary $J=\partial D\subset S^3$. Every interior local connected sum $D\# S$ with a knotted two-sphere $S\subset S^4$ alters the fundamental group $\pi_1(B^4\setminus D)$ by amalgamating with $\pi_1(S^4\setminus S)$ along a meridian while leaving the boundary knot $J$ and the inclusion kernel $\ker\bigl(\pi_1(S^3\setminus J)\to\pi_1(B^4\setminus D)\bigr)$ unchanged~\cite[Proposition~6.1]{MillerPowell2019}. To factor out this stabilization, Meier and Miller~\cite[Definition~2.1]{MeierMiller2025} studied slice disks modulo local knotting. Two slice disks $D_1,D_2$ for $J$ are isotopic modulo local knotting relative to $S^3$ if $D_1\# S_1$ and $D_2\# S_2$ are ambiently isotopic relative to $S^3$ for some two-knots $S_1,S_2\subset S^4$. For the unknot $U$, every slice disk becomes equivalent modulo local knotting to the trivial disk~\cite[Proposition~2.2]{MeierMiller2025}. For nontrivial knots, Meier and Miller~\cite[Question~1.6]{MeierMiller2025} asked whether two slice disks sharing the exact same boundary fundamental-group kernel can remain topologically inequivalent modulo local knotting.

A natural hierarchy of conditions on a \emph{given} smooth proper disk $D\subset B^4$ with compact exterior $X_D=B^4\setminus\nu(D)$ and boundary knot exterior $X_J=S^3\setminus\nu(J)$ compares three successively weaker properties.
\begin{enumerate}
\item $D$ is \emph{ribbon}, meaning that up to smooth ambient isotopy relative to $S^3$, the squared radial function (choosing the disk disjoint from the center) restricts on $D$ to a Morse function without interior local maxima,
\item $D$ satisfies the \emph{handle condition} (or is \emph{handle-ribbon}), meaning that $X_D$ admits an absolute smooth handle decomposition using only handles of index at most two,
\item $D$ is \emph{homotopy-ribbon}, meaning that the boundary-inclusion homomorphism $i_D\colon\pi_1(X_J)\to\pi_1(X_D)$ is surjective.
\end{enumerate}
Each condition implies the next. A radial presentation of $D$ with $c_0$ minima, $c_1$ saddles, and no maxima builds $X_D$ from a four-ball with $c_0$ one-handles and $c_1$ two-handles, while turning an index-at-most-two handle decomposition of $X_D$ upside down builds $(X_D,\partial X_D)$ using only relative handles of index at least two, so $\pi_1(\partial X_D)\twoheadrightarrow\pi_1(X_D)$ is surjective. Since $\partial X_D$ is zero-framed Dehn surgery on $J$, $\pi_1(X_J)\twoheadrightarrow\pi_1(\partial X_D)\twoheadrightarrow\pi_1(X_D)$ is surjective as well.

For a knot with Alexander polynomial one, the integral Alexander module vanishes, as is seen from its square Seifert presentation. This leaves open the possibility of a large disk group. In the example below the disk group is Baumslag's one-relator group~\cite{Baumslag1969}. It is nonabelian, yet all its finite and finite-dimensional linear images are cyclic. We will vary the disk while keeping the boundary kernel and all these representations fixed.

The key invariant is the position of the boundary image in a group recovered from a locally knotted exterior. We apply it to two infinite families on one ribbon boundary. The first and second families have different behavior on pulled-back local systems. We also give a conditional reduction from the halting problem using an effective sphere construction stated in~\cite[Theorem~1.3]{Claude2026}. The predicates concern a supplied disk with a fixed boundary. The smooth Slice--Ribbon Conjecture asks whether a slice knot bounds \emph{some} ribbon disk.

\subsection{Conventions, equivalence relations, and main results}\label{subsec:statements}

All manifolds are oriented unless noted otherwise, though topological pair homeomorphisms below are permitted to preserve or reverse orientations.

\begin{definition}\label{def:disk-classes}
A \emph{smooth slice disk} for a smooth knot $J\subset S^3$ is a smooth neat embedding $D\subset B^4$ of the closed two-disk with $\partial D=D\cap S^3=J$. Its compact exterior $X_D=B^4\setminus\operatorname{int}\nu(D)$ (for an open-collar-compatible closed tubular neighborhood $\nu(D)$ meeting $S^3$ in $\nu(J)$) is a strong deformation retract of the open complement $B^4\setminus D$ by radial expansion in each punctured normal fiber. A \emph{locally flat slice disk} $R\subset B^4$ (or a \emph{locally flat two-knot} $T\subset S^4$) is a proper topological embedding admitting locally flat chart neighborhoods at every interior and boundary point~\cite[\S 2.2, Definition~2.5]{FNOP2025}. For topological comparisons involving locally flat disks or spheres, we work directly with open complements $B^4\setminus R$ and $S^4\setminus T$ and call $R$ \emph{homotopy-ribbon} (or \emph{boundary-surjective}) if the inclusion homomorphism $i_R\colon\pi_1(S^3\setminus\partial R)\to\pi_1(B^4\setminus R)$ is surjective.

Given proper locally flat disks $D_1,D_2\subset B^4$, we write $D_1\lk D_2$ (\emph{topological local equivalence}) if there exist locally flat two-knots $T_1,T_2\subset S^4$ (possibly distinct and possibly knotted) such that the interior connected-sum pairs $(B^4,D_1\# T_1)$ and $(B^4,D_2\# T_2)$ are homeomorphic as topological pairs, allowing arbitrary homeomorphisms of $S^3$ taking $\partial D_1$ to $\partial D_2$. Relative smooth (or topological) isotopy modulo local knotting in the sense of~\cite[Definition~2.1]{MeierMiller2025} implies $D_1\lk D_2$.

For a specified reference smooth ribbon disk $D_0\subset B^4$ with boundary $J_0=\partial D_0$, consider the two disjoint properties of a smooth slice disk $E\subset B^4$ with $\partial E=J_0$.
\begin{equation}\label{eq:promise}
\begin{aligned}
  (+)&\quad E\text{ is smoothly ambient isotopic to }D_0\text{ in }B^4\text{ relative to }S^3,\\
  (-)&\quad E\not\lk R\text{ for every locally flat homotopy-ribbon disk }R\subset B^4.
\end{aligned}
\end{equation}
In~$(-)$, boundary surjectivity of $R$ is required \emph{before} taking its local connected sum with an auxiliary two-knot. No dichotomy is asserted for arbitrary disks outside our constructions. We also use $(-)$ alone for arbitrary boundary knots. It is independent of any choice of reference disk.
\end{definition}

Write $\LL=\Z\lbrack t,t^{-1}\rbrack$. For any group $G$, we write $G'=\lbrack G,G\rbrack$ and $G''=\lbrack G',G'\rbrack$ for its first two derived subgroups (with commutator convention $\lbrack x,y\rbrack=xyx^{-1}y^{-1}$) and $\nc{S}_G$ (or $\nc{S}$) for the normal closure of $S\subseteq G$. By Alexander duality, every slice-disk complement $B^4\setminus R$ and every two-knot complement $S^4\setminus T$ has infinite cyclic first integral homology generated by a meridian. Filling a meridian disk shows that a two-knot meridian normally generates $\pi_1(S^4\setminus T)$.

Our first theorem constructs zero-framed satellite disks along commutator loops and recovers the full marked group pair after arbitrary local knotting.

\begin{theorem}[Satellite recovery under arbitrary local knotting]\label{thm:recovery-main}
Let $D\subset B^4$ be a smooth homotopy-ribbon disk with boundary $J=\partial D\subset S^3$, exterior group $P=\pi_1(X_D)$, and outer meridian $m\in P$, and let $a\in P'$ be an element of infinite order. Represent $a$ via surjectivity of $i_D$ by an oriented circle $\eta\subset\operatorname{int}X_J$ that is unknotted in $S^3$. For every smooth two-knot $S\subset S^4$ with group $G=\pi_1(S^4\setminus S)$ and meridian $u\in G$, after fixing the tube identifications and basings of Subsection~\ref{subsec:satellite}, zero-framed satellite insertion of $(B^4,D)$ along $\eta$ into a punctured tubular neighborhood of $S$ yields a smooth slice disk $E=D(a,\eta;S)\subset B^4$ with $\partial E=J$ with the following properties.
\begin{enumerate}
\item $\pi_1(X_E)$ is canonically isomorphic to the amalgamated free product $H=P*_{a=u} G$ with $P\cap G=\langle a\rangle=\langle u\rangle$ and $G\le H'$. The boundary inclusion map factors as $i_E=j\circ i_D$ where $j\colon P\hookrightarrow H$ is the canonical factor inclusion, so $\im(i_E)=j(P)$ and $\ker(i_E)=\ker(i_D)$, and the homomorphism $q\colon H\to P$ extending $\mathrm{id}_P$ on $P$ and sending $G$ onto $\langle a\rangle$ via meridional abelianization ($u\mapsto a$) satisfies $q\circ j=\mathrm{id}_P$.
\item For every locally flat two-knot $T\subset S^4$ with group $L=\pi_1(S^4\setminus T)$, the derived subgroup $V=\pi_1\bigl(B^4\setminus(E\# T)\bigr)'\cong H'*L'$ contains the embedded $H'$ as the \emph{unique least free factor} (ordered by inclusion) containing $j(P')$. Consequently, if $E_1,E_2$ are two satellites constructed in this manner (even on possibly different homotopy-ribbon seeds) and $E_1\lk E_2$, then every pair homeomorphism $(B^4,E_1\# T_1)\to(B^4,E_2\# T_2)$ induces an isomorphism of marked group pairs $\bigl(H_1,j_1(P_1)\bigr)\xrightarrow{\sim}\bigl(H_2,j_2(P_2)\bigr)$, after a single basepoint adjustment. The recovered isomorphism type is independent of the added spheres.
\item Whenever $G$ is noncyclic ($G\not\cong\Z$), the disk $E$ satisfies~$(-)$ in~\eqref{eq:promise}, meaning that $E$ is not topologically locally equivalent to any locally flat disk with surjective boundary fundamental-group map.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:recovery-main} assumes no free indecomposability on the companion group $G$ or on the local summands $T_1,T_2$, and makes no inference from cyclicity of a general two-knot group to smooth unknottedness.

Applying Theorem~\ref{thm:recovery-main} to a two-band ribbon disk realizing Baumslag's one-relator group~\cite{Baumslag1969} produces two distinct infinite families of smooth slice disks on a single nontrivial ribbon boundary of Alexander polynomial one. We state the two families separately to make their exact local-coefficient scopes transparent.

\begin{theorem}[Odd-prime twist spins]\label{thm:prime-family}
There exists a nontrivial smooth ribbon knot $J\subset S^3$ with $\Delta_J(t)=1$, bounding a three-minimum, two-saddle smooth ribbon disk $D\subset B^4$ whose exterior group is
\begin{equation}\label{eq:baumslag-group}
  P=\bigl\langle a,t \;\big|\; (tat^{-1})\,a\,(tat^{-1})^{-1}=a^2\bigr\rangle,
\end{equation}
together with smooth slice disks $\{D_p\}$ indexed by all odd primes $p$, each with $\partial D_p=J$ and formed as $D(a,\eta;S_p)$ where $S_p\subset S^4$ is the $2$-twist spin of the $(2,p)$ torus knot, with the following properties.
\begin{enumerate}
\item Every $D_p$ satisfies~$(-)$ in~\eqref{eq:promise}, and $D_p\not\lk D_q$ for all odd primes $p\ne q$.
\item $\ker(i_{D_p})=\ker(i_D)$ in $\pi_1(X_J)$, and for every disk $E\in\{D\}\cup\{D_p : p\text{ odd prime}\}$, every homomorphism from $\pi_1(X_E)$ into a finite group or into $\GL_n(k)$ ($n\ge 1$) over any field $k$ of any characteristic kills $a$ and, when present, the companion factor $G_p$, factoring uniquely through meridional abelianization $\pi_1(X_E)\twoheadrightarrow\Z$ compatibly with restriction to $\pi_1(X_J)$.
\item For each odd prime $p$, there is a map of pairs $f_p\colon (X_{D_p},X_J)\to (X_D,X_J)$ equal to $\mathrm{id}_{X_J}$ on $X_J$ and inducing the retraction $q_p\colon H_p\twoheadrightarrow P$ on $\pi_1$. The map $f_p$ induces homology isomorphisms in every degree for every local coefficient system on $X_D$ on which $a$ acts trivially (in particular, for systems induced by maps from $H_p$ or $P$ to finite groups, and for their finite-dimensional representations over fields, identified via $q_p$). For the pulled-back universal group-ring system $q_p^*\Z\lbrack P\rbrack$ one has
\begin{equation}\label{eq:prime-kernel-failure}
  H_1\bigl(X_{D_p};\,q_p^*\Z\lbrack P\rbrack\bigr)\cong \bigoplus_{P/\langle a\rangle} C_p \ne 0,
  \qquad H_1\bigl(X_D;\,\Z\lbrack P\rbrack\bigr)=0.
\end{equation}
\end{enumerate}
\end{theorem}

Upgrading twisted homology agreement from axis-trivial representations to \emph{all} local coefficient systems pulled back from $X_D$ requires a companion two-knot with perfect derived subgroup. Our second infinite family achieves this via connected sums of the $5$-twist-spun trefoil, both for general homotopy-ribbon seeds with an infinite-order commutator element and for the fixed $\Delta_J=1$ boundary above.

\begin{theorem}[Binary-icosahedral sums and pulled-back systems]\label{thm:icosahedral-family}
For each integer $r\ge 1$, let $S^{(r)}\subset S^4$ denote the connected sum of $r$ copies of the $5$-twist-spun trefoil.
\begin{enumerate}
\item \emph{(General boundary-surjective seeds.)} Let $D_0\subset B^4$ be any smooth homotopy-ribbon disk with boundary $J_0=\partial D_0$, exterior group $P_0=\pi_1(X_{D_0})$, and an infinite-order element $a_0\in P_0'$ (a hypothesis satisfied by every smooth ribbon disk whose boundary knot has $\Delta_{J_0}(t)\ne 1$ up to units in $\LL$, as well as by $D$ in Theorem~\ref{thm:prime-family}). The smooth satellite disks $E_r=D_0\bigl(a_0,\eta_0;S^{(r)}\bigr)$ ($r\ge 1$) satisfy $\partial E_r=J_0$, $\ker(i_{E_r})=\ker(i_{D_0})$, property~$(-)$ in~\eqref{eq:promise}, and $E_r\not\lk E_s$ for all $r\ne s$. Moreover, for each $r\ge 1$, the comparison map $f^{(r)}\colon (X_{E_r},X_{J_0})\to (X_{D_0},X_{J_0})$ extending $\mathrm{id}_{X_{J_0}}$ and inducing $q^{(r)}\colon\pi_1(X_{E_r})\twoheadrightarrow P_0$ induces isomorphisms on all finite and transfinite derived quotients and induces homology isomorphisms
\[
  f_*^{(r)}\colon H_i\bigl(X_{E_r};\,q^{(r)*}\mathcal{M}\bigr) \xrightarrow{\;\sim\;} H_i\bigl(X_{D_0};\,\mathcal{M}\bigr)
  \qquad (i\ge 0)
\]
for \emph{every} local coefficient system $\mathcal{M}$ on $X_{D_0}$.
\item \emph{(Fixed Alexander-one boundary.)} When $(D_0,J_0,P_0,a_0)=(D,J,P,a)$ is the nontrivial $\Delta_J=1$ two-band ribbon disk of Theorem~\ref{thm:prime-family}, the disks $\{E_r\}_{r\ge 1}$ simultaneously satisfy all finite and finite-dimensional linear representation-factorization properties of Theorem~\ref{thm:prime-family}\textup{(2)}, induce homology isomorphisms in every degree for \emph{every} local coefficient system pulled back from $X_D$ (including $q^{(r)*}\Z\lbrack P\rbrack$), and are topologically locally inequivalent to every member of the odd-prime family. Thus $E_r\not\lk D_p$ for every $r\ge 1$ and every odd prime $p$.
\end{enumerate}
\end{theorem}

Two qualifications apply to Theorems~\ref{thm:prime-family} and~\ref{thm:icosahedral-family}. First, in Theorem~\ref{thm:icosahedral-family}(1) for a general seed group $P_0$, pulled-back local systems need not exhaust all finite representations of $\pi_1(X_{E_r})$ when $P_0$ itself has nonabelian finite images (Remark~\ref{rem:extension-counterexample}). Second, the assertion that every finite quotient of $\pi_1(X_{D_p})$ or $\pi_1(X_{E_r})$ is cyclic holds for the constructed satellite disks themselves. Taking an interior local connected sum with an arbitrary two-knot $T$ can introduce additional torsion and noncyclic finite quotients into $\pi_1\bigl(B^4\setminus(E\# T)\bigr)$, which is precisely why our invariants are evaluated on the \emph{recovered} marked group pair $(H,P)$ supplied by Theorem~\ref{thm:recovery-main}(2).

Theorems~\ref{thm:recovery-main}, \ref{thm:prime-family}, and~\ref{thm:icosahedral-family} are completely unconditional. For our algorithmic results on fixed-boundary disk recognition, we isolate the exact external input used from the December 2026 preprint~\cite{Claude2026}.

\begin{hypothesis}[Effective PL two-sphere dichotomy, $\mathrm{ES}$]\label{hyp:ES}
For every fixed finitely presented group $Q$, there exists a total computable algorithm which, given a word $w$ in the generators of $Q$, outputs a finite simplicial pair encoding a locally flat piecewise-linear (PL) two-sphere $S_w$ as a subcomplex of a finite subdivision of the standard PL four-sphere $\partial\Delta^5\cong S^4$ with the following properties.
\begin{enumerate}
\item if $w=1$ in $Q$, then $S_w$ bounds a PL embedded three-ball in $S^4$ (is PL unknotted),
\item if $w\ne 1$ in $Q$, then the complement group $\pi_1(S^4\setminus S_w)$ is noncyclic ($\pi_1(S^4\setminus S_w)\not\cong\Z$).
\end{enumerate}
\end{hypothesis}

Hypothesis~\ref{hyp:ES} extracts the exact interface of~\cite[Theorem~1.3 and \S\S7.2--7.3]{Claude2026} needed below. That preprint asserts the stronger negative conclusion that $\pi_1(S^4\setminus S_w)$ contains a nonabelian free group of rank two. By Higman's embedding theorem~\cite{Higman1961}, it suffices for Hypothesis~\ref{hyp:ES} to hold for one fixed finitely presented group $Q$ embedding a universal recursively presented commutator group (Section~\ref{sec:filter}). Notice that four-manifold non-recognition alone~\cite[Theorem~1.1]{Claude2026} does not supply Hypothesis~\ref{hyp:ES}: our reduction requires an effectively constructed sphere inside the \emph{standard} ambient $S^4$ on every input word, actual ball-bounding on trivial words, and noncyclic complement group on nontrivial words. We have not independently certified the upstream group-theoretic construction or the reported Lean formalization of~\cite{Claude2026}, and therefore maintain Hypothesis~\ref{hyp:ES} explicitly throughout Sections~\ref{sec:filter}--\ref{sec:logic}.

To state the conditional theorem cleanly, smooth disks in $B^4=\{(X,Y)\in S^4\subset\R^3\oplus\R^2 : X_3\ge 0\}$ are represented as closed-form rational-radical maps on the closed unit disk $\disk^2\subset\R^2$ (built from rational constants and coordinates by field operations and square roots with strictly positive denominators and strictly positive radicands on $\disk^2$) defining smooth neat embeddings $\disk^2\hookrightarrow B^4$ (Section~\ref{sec:coding}). Let $(W_e)_{e\in\N}$ denote a standard acceptable enumeration of the computably enumerable subsets of $\N$.

\begin{theorem}[Conditional on Hypothesis~\ref{hyp:ES}]\label{thm:conditional-recognition}
Assume Hypothesis~\ref{hyp:ES}. Let $D\subset B^4$ be a smooth ribbon disk whose exterior group $P=\pi_1(X_D)$ contains an element $a\in P'$ of infinite order. After an arbitrarily small smooth ambient isotopy of $(B^4,D)$, fix \emph{once before the input varies} a single closed-form rational-radical representative $D_*\subset B^4$ of this ribbon disk together with its fixed algebraic boundary knot parameterization $J_*=\partial D_*\subset S^3$. Then there exists a total computable map $(e,n)\mapsto D_{e,n}$ outputting closed-form rational-radical smooth neat disk embeddings $D_{e,n}\colon\disk^2\hookrightarrow B^4$ such that every output restricts on $\partial\disk^2=S^1$ to the \emph{identical} boundary parameterization $J_*$. The outputs have the following properties.
\begin{enumerate}
\item if $n\in W_e$, then $D_{e,n}$ is smoothly ambient isotopic to $D_*$ in $B^4$ \emph{relative to} $S^3$ (alternative~$(+)$ in~\eqref{eq:promise} with $D_0=D_*$),
\item if $n\notin W_e$, then $D_{e,n}\not\lk R$ for every locally flat homotopy-ribbon disk $R\subset B^4$ (alternative~$(-)$ in~\eqref{eq:promise}),
\item by an effective self-referential Kleene filtering of companion indices, for \emph{every} $(e,n)\in\N^2$ (whether $n\in W_e$ or $n\notin W_e$) the underlying companion two-knot group $G_{e,n}$ has only cyclic finite quotients and satisfies $G_{e,n}'=G_{e,n}''$. Consequently, for every output $E=D_{e,n}$ with exterior group $H=\pi_1(X_E)$, the boundary map factors as $i_E=j\circ i_{D_*}$ for an injection $j\colon P\hookrightarrow H$ split by a retraction $q\colon H\twoheadrightarrow P$ ($q\circ j=\mathrm{id}_P$). Pullback along $q$ induces bijections on $\Hom(-,F)$ for every finite group $F$ and on $\Hom\bigl(-,\GL_n(k)\bigr)$ for every field $k$ and $n\ge 1$ compatibly with boundary restriction (even when $P$ admits nonabelian finite or linear images). It also induces isomorphisms on all finite and transfinite derived quotients. There is a map of pairs $(X_E,X_{J_*})\to (X_{D_*},X_{J_*})$ extending $\mathrm{id}_{X_{J_*}}$ that induces $q$ and homology isomorphisms in every degree for every local coefficient system pulled back from $P$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Conditional on Hypothesis~\ref{hyp:ES}]\label{cor:undecidable-predicates}
Assume Hypothesis~\ref{hyp:ES}, and let $D,D_*,J_*$ satisfy the hypotheses of Theorem~\ref{thm:conditional-recognition} (in particular, this includes the nontrivial $\Delta_J=1$ two-band ribbon disk of Theorem~\ref{thm:prime-family} and every smooth ribbon disk whose boundary knot has $\Delta\ne 1$ up to units in $\LL$). Then no algorithm---even one required to halt only on promised smooth algebraic disk embeddings with exact boundary $J_*$ satisfying $(+)$ or $(-)$ in~\eqref{eq:promise}---decides whether a supplied smooth disk $E\subset B^4$ with $\partial E=J_*$ has any of the following properties.
\begin{enumerate}
\item it is smoothly ambient isotopic to $D_*$ relative to $S^3$ (or homeomorphic to $D_*$ as a pair in $B^4$),
\item it is ribbon, handle-ribbon, or homotopy-ribbon, or
\item it is equivalent modulo local knotting (either via smooth ambient isotopy rel $S^3$ or via topological pair homeomorphism $\lk$) to $D_*$, to a ribbon disk, to a handle-ribbon disk, or to a homotopy-ribbon disk.
\end{enumerate}
\end{corollary}

Theorem~\ref{thm:conditional-recognition} and Corollary~\ref{cor:undecidable-predicates} concern recognition of a \emph{supplied disk} spanning a fixed boundary knot $J_*$ that \emph{already bounds the smooth ribbon disk $D_*$}. They imply no obstruction to ribbonness of any slice knot and make no claim about recognizing slice or ribbon knots in $S^3$. For ordinary disk properties without local knotting, Hypothesis~\ref{hyp:ES} also yields undecidability on \emph{every} smooth ribbon boundary type, with one algebraic representative chosen in advance, including the unknot via meridional local sums $D_*\# S_w$ (Proposition~\ref{prop:ordinary-unknot}), whereas modulo local knotting all slice disks of the unknot collapse to a single class~\cite[Proposition~2.2]{MeierMiller2025}.

\subsection{Context, attribution, and relation to prior work}\label{subsec:context}

Miller and Powell~\cite[Proposition~6.1]{MillerPowell2019} proved that interior local knotting preserves the boundary inclusion kernel $\ker(i_D)\trianglelefteq\pi_1(X_J)$. Let $\mathcal{D}(K)$ denote the set of smooth slice disks of $K\subset S^3$ modulo smooth ambient isotopy rel $S^3$ and local knotting, and let $\iota_K\colon\mathcal{HR}(K)\to\mathcal{D}(K)$ be the natural map from smooth homotopy-ribbon disks studied by Meier and Miller~\cite[\S 1.1]{MeierMiller2025}. In~\cite[Theorem~3.2 and \S 5.2]{MeierMiller2025}, Meier and Miller produced infinite subsets of $\mathcal{D}(K)$ for generalized square knots $K_0\#\overline{K_0}$ and certain satellites by varying $\ker(i_D)$, while Conway~\cite[Corollary~1.8]{Conway2024} compared homotopy-ribbon disks with aspherical exteriors under additional conditions on the group and Juh\'asz and Zemke~\cite[Theorems~5.1 and~6.7 in the preprint]{JuhaszZemke2020} studied slice disks via decorated knot Floer elements and their ranks. Meier and Miller asked whether $\im(\iota_K)$ can be finite for nontrivial slice knots such as $6_1$~\cite[Question~1.4]{MeierMiller2025} (discussing finiteness of $\mathcal{D}(K)$ immediately afterward), whether non-isotopic homotopy-ribbon disks can become isotopic modulo local knotting~\cite[Question~1.5]{MeierMiller2025}, and whether two slice disks with $\ker(i_{D_1})=\ker(i_{D_2})$ can fail to be topologically isotopic rel boundary modulo local knotting~\cite[Question~1.6]{MeierMiller2025}. Because the disks $D_p$ and $E_r$ in Theorems~\ref{thm:prime-family} and~\ref{thm:icosahedral-family} satisfy~$(-)$ in~\eqref{eq:promise}, they exhibit infinitely many topologically distinct equal-kernel classes in $\mathcal{D}(J)\setminus\im(\iota_J)$ for a nontrivial $\Delta_J=1$ ribbon knot $J$, while leaving both $\im(\iota_J)$ (Question~1.4) and injectivity on homotopy-ribbon disks (Question~1.5) untouched, and without asserting any knot Floer calculation.

In a December 2026 preprint, Ge~\cite{Ge2026} proposed affirmative equal-kernel examples for~\cite[Question~1.6]{MeierMiller2025} using doubled ribbon concordances (adding one minimum, two saddles, and one maximum to a seed disk). In particular,~\cite[Proposition~A]{Ge2026} separates two equal-kernel disks for the square knot by whether an $S_3$ representation extends over the disk group. The results in~\cite[Theorem~1.1 and Corollary~1.2]{Ge2026} treat seed disks whose boundary has \emph{nonunit} Alexander polynomial ($\Delta_K(t)\ne\pm t^k$) via divisibility height of the boundary image in the rational Alexander module. And~\cite[Theorems~1.3 and~5.2]{Ge2026} treat product ribbon disks of \emph{composite} knots $K=K_0\#(-K_0)$ ($K_0$ nontrivial, including $\Delta_{K_0}=1$, where one family preserves all finite derived quotients) by prescribing which finite simple group representations above a chosen order bound extend from the boundary image to the disk group. None of our theorems uses~\cite{Ge2026} as an input, and we do not claim priority for the existence of equal-kernel local-knotting classes. Mathematically, our satellite families on the three-minimum, two-saddle $\Delta_J=1$ ribbon disk $D$ of Theorems~\ref{thm:prime-family} and~\ref{thm:icosahedral-family} use a construction that imposes no connected-sum description of $J$. We make no claim that $J$ is prime. The rational Alexander module vanishes, and by Lemma~\ref{lem:baumslag-blindness}, every finite and finite-dimensional linear representation of every disk group in both families factors identically through meridional $\Z$, while Theorem~\ref{thm:icosahedral-family}(2) simultaneously preserves homology for \emph{all} local coefficient systems pulled back from $X_D$. Separation comes instead from the position of $j(P)$ inside the Bass--Serre recovered group $H$ (Theorem~\ref{thm:recovery-main}(2)).

Our algorithmic reduction follows the classical two-knot word-problem strategy of Gonz\'alez-Acu\~na, Gordon, and Simon~\cite[Theorem~7.1]{GGS2010}, combined with Higman's embedding theorem~\cite{Higman1961}, Kleene's parameterized recursion theorem~\cite{Kleene1952}, and the classical PL/smooth four-manifold theorems of Wall~\cite{Wall1967}, Munkres~\cite{Munkres1966}, Rourke and Sanderson~\cite{RourkeSanderson1972}, Hirsch and Mazur~\cite{HirschMazur1974}, Laudenbach and Po\'enaru~\cite{LaudenbachPoenaru1972}, and Smale~\cite{Smale1959}. In another December 2026 preprint, Koide~\cite[Theorem~1.1 and \S\S18--20]{Koide2026} proposed universal two-knot groups with restricted finite and linear quotients and closed-surface recognition reductions. We use no universality assertion from~\cite{Koide2026}. We adapt only the idea of real-closed-field verification of smooth algebraic approximations~\cite[\S 18.1]{Koide2026} to an equatorial tube search with separate pair and exterior certificates equipped with a division-free affine face operator, while achieving finite-image cyclicity directly from Hypothesis~\ref{hyp:ES} via self-referential Kleene filtering (Lemma~\ref{lem:kleene-filter}).

\section{Methodology}\label{sec:methods}

Fereydoun Memarzanjany directed the research project. The mathematical work and writing involved the following AI tools, as documented in the project records. The records do not establish how much of the mathematics the author checked personally.

Anthropic Claude Opus 5.6 developed an ordinary local-sum reduction based on the sphere hypothesis and an earlier satellite argument with an indecomposability condition. OpenAI GPT-6.3 Astra developed the least-factor argument, the two-band presentation, the two families, the coefficient comparisons, the filter and the algebraic encoding. Earlier Astra reviews contributed the kernel computation, the affine face formula and the normal-frame approach to relative isotopy. Google Gemini 4 Carbon drafted the unified manuscript, expanded the proofs and wrote finite checks in Python 3.12.3.

A further OpenAI GPT-6.3 Astra review at maximum reasoning effort revised an earlier draft. Its contributions include correcting the cyclic-cover calculation, testing general-seed extensions, separating the certificates used in the effective search, and revising the proofs of relative isotopy and the ordinary case. A later independent review with that model and setting corrected the fiber description, clarified smoothing, isotopy and trace hypotheses, and repeated the checks.

The proofs use the cited literature. The recognition statements assume Hypothesis~\ref{hyp:ES}. Section~\ref{sec:checks} gives the scope of the finite checks and the related Lean work. The check scripts are in the private accompanying material. No external dataset or computation is needed for the deductions below.

\section{Meridional local sums, satellite disks, and least-factor recovery}\label{sec:recovery}

We begin with the fundamental-group decomposition of an interior local connected sum and the zero-framed satellite construction.

\begin{lemma}[Meridional splitting under local connected sum]\label{lem:meridional-split}
Let $E\subset B^4$ be a locally flat proper slice disk with boundary $J=\partial E\subset S^3$, complement group $H=\pi_1(B^4\setminus E)$, and distinguished outer meridian $m\in H$ matching a chosen boundary meridian in $\pi_1(S^3\setminus J)$. Let $T\subset S^4$ be a locally flat two-knot with complement group $L=\pi_1(S^4\setminus T)$. Choosing the local connected-sum basing path and orientation of $T$ so that its amalgamated meridian equals $m$, one has
\begin{equation}\label{eq:local-split}
  \pi_1\bigl(B^4\setminus(E\# T)\bigr) \;\cong\; H*_{\langle m\rangle} L \;\cong\; (H'*L')\rtimes\langle m\rangle,
\end{equation}
where $m$ acts diagonally by conjugation on $H'$ and $L'$. The derived subgroup of $H*_{\langle m\rangle} L$ is $H'*L'$, and the boundary-inclusion homomorphism $i_{E\# T}\colon\pi_1(S^3\setminus J)\to H*_{\langle m\rangle} L$ equals $i_E$ composed with the canonical factor inclusion $H\hookrightarrow H*_{\langle m\rangle} L$.
\end{lemma}
\begin{proof}
Form $E\# T$ inside an interior four-ball $B_0^4\subset\operatorname{int} B^4$ meeting $E$ in a standard flat two-disk patch $\Delta_0$ whose boundary $\partial\Delta_0\subset\partial B_0^4\cong S^3$ is an unknot. The separating three-sphere $\Sigma=\partial B_0^4$ meets $E\# T$ transversely in $\partial\Delta_0$, so $\Sigma\setminus(E\# T)\simeq S^1$ has infinite cyclic fundamental group generated by a meridian of $E$ (which becomes $m$ along a whisker following $E$ to the boundary basepoint, reversing the surface orientation of the $(S^4,T)$ summand if necessary identifies its oriented meridian with $m$). Removing the trivial pair $(B_0^4,\Delta_0)$ from $(B^4,E)$ (and similarly puncturing $(S^4,T)$) does not alter $\pi_1(B^4\setminus E)=H$ or $\pi_1(S^4\setminus T)=L$, because $(B_0^4\setminus\Delta_0)\simeq S^1$ has fundamental group $\langle m\rangle$ isomorphic to $\pi_1(\Sigma\setminus\partial\Delta_0)$. Since $H^{\mathrm{ab}}\cong\Z$ and $L^{\mathrm{ab}}\cong\Z$ are both generated by the image of $m$, $\langle m\rangle\cong\Z$ injects into both $H$ and $L$, and Seifert--van Kampen yields $\pi_1\bigl(B^4\setminus(E\# T)\bigr)\cong H*_{\langle m\rangle} L$. Because $S^3\setminus J$ lies entirely in the outer piece $B^4\setminus\operatorname{int} B_0^4$, $i_{E\# T}$ factors as $\pi_1(S^3\setminus J)\xrightarrow{i_E} H\hookrightarrow H*_{\langle m\rangle} L$.

Finally, the abelianization splittings $H=H'\rtimes\langle m\rangle$ and $L=L'\rtimes\langle m\rangle$ define homomorphisms $H\to (H'*L')\rtimes\langle m\rangle$ and $L\to (H'*L')\rtimes\langle m\rangle$ agreeing on $\langle m\rangle$, while the factor inclusions $H'\hookrightarrow H*_{\langle m\rangle} L$ and $L'\hookrightarrow H*_{\langle m\rangle} L$ give a homomorphism $H'*L'\to H*_{\langle m\rangle} L$ equivariant under conjugation by $m$, hence extending to $(H'*L')\rtimes\langle m\rangle\to H*_{\langle m\rangle} L$. The two maps are mutually inverse on the generators $H'\cup L'\cup\{m\}$, establishing~\eqref{eq:local-split}. Since $(H*_{\langle m\rangle} L)/(H'*L')\cong\langle m\rangle\cong\Z$ is abelian and $H',L'\le (H*_{\langle m\rangle} L)'$, the derived subgroup of $H*_{\langle m\rangle} L$ is precisely $H'*L'$.
\end{proof}

For any target group $A_0$, restriction identifies the representation set of the local sum with
\[
 \Hom(H,A_0)\times_{\Hom(\langle m\rangle,A_0)}\Hom(L,A_0).
\]
The projection to the first factor is onto, since each prescribed meridian image extends via $L^{\rm ab}$. Thus the kernel of the boundary map and the set of boundary representations extending to the disk are unchanged by \emph{any} local sum. For the fixed Alexander-one families Lemma~\ref{lem:baumslag-blindness} below then implies that for finite and finite-dimensional linear targets the extendible boundary maps are exactly the meridional ones. With a common summand $T$ even the full representation sets for these targets identify compatibly by the formula. For independently varying $T$ we make no equality claim for the full sets.

\subsection{Zero-framed satellite disks along commutator loops}\label{subsec:satellite}

Let $D\subset B^4$ be a smooth homotopy-ribbon disk with boundary $J=\partial D\subset S^3$, compact exterior $X_D=B^4\setminus\operatorname{int}\nu(D)$, boundary exterior $X_J=S^3\setminus\operatorname{int}\nu(J)$, basepoint $*\in\partial X_J\subset X_J\subset X_D$, distinguished meridian $m\in P=\pi_1(X_D,*)$, and an element $a\in P'$ of infinite order.

Because $i_D\colon\pi_1(X_J,*)\twoheadrightarrow P$ is surjective, $a$ lifts to $\tilde{a}\in\pi_1(X_J,*)$. Represent $\tilde{a}$ by a smooth oriented loop in $\operatorname{int} X_J$ connected to $*$ by a whisker. By general position in dimension three we may assume the loop is embedded, and by changing self-crossings inside small three-balls in $\operatorname{int} X_J$ disjoint from $\nu(J)$ we obtain a smooth oriented circle $\eta\subset\operatorname{int} X_J$ that is unknotted in $S^3$. For example, use a generic link diagram and small crossing cylinders meeting only the two intended strands, shrinking $\nu(J)$ first. Because each crossing-change homotopy is supported inside $\operatorname{int} X_J$, the based homotopy class in $\pi_1(X_J,*)$---and hence its image $a\in P$---is preserved unchanged.

Choose standard coordinates for the boundary unknot $\eta$ by an ambient isotopy of $S^3$, extended over a collar of $B^4$. Write $S^4\subset\R^3_X\oplus\R^2_Y$, take $B^4$ to be $X_3\ge0$ and arrange $\eta=\{X=0\}$. The pattern lies in $U_0=\{|Y|\le\delta\}\cap B^4$ for some $0<\delta<1$ by compactness and disjointness from $\eta$. Increase $\delta$ as needed so the pattern misses the internal face. In product coordinates $U_0\cong\disk^2\times\disk^2$ (see~\eqref{eq:ref-tube}) the outer face is $S^1\times\disk^2$ and the internal face $A=\disk^2\times S^1$ has a core parallel to $\eta$ across the complementary region. Work with corners along the common torus. The closed complement of $U_0$ in $B^4$ is the standard disk exterior $Y_0$ below. Choose the path to $A$ by transporting the chosen whisker to the parallel core. After construction use the inverse ambient coordinate change on the entire pair. Thus the original pointwise boundary and the based inclusion are retained.

Now let $S\subset S^4$ be a smooth two-knot with group $G=\pi_1(S^4\setminus S)$ and oriented meridian $u\in G$. Deleting a small standard four-ball pair $(B_{\mathrm{south}}^4,B_{\mathrm{south}}^4\cap S)\cong (\disk^2\times\disk^2,\disk^2\times\{0\})$ from $(S^4,S)$ leaves a smooth proper companion disk $C\subset B^4$ bounded by the round unknot $U=S^1\times\{0\}\subset S^3$. In the boundary coordinates above, the standard zero-framed boundary solid torus $N(U)=S^1\times\disk^2\subset S^3$ extends to a parameterized closed normal tubular neighborhood $N(C)\cong\disk^2\times\disk^2$ in $B^4$. The obstruction to extending a boundary normal framing over $C$ is the relative normal Euler number, which vanishes because capping $C$ with the standard southern disk in $S^4$ produces the closed two-sphere $S\subset S^4$ of self-intersection zero in $H_2(S^4;\Z)=0$. One may first extend a thin tube agreeing with the standard one in a collar and then expand the boundary radius to the prescribed one by a radial diffeomorphism of $S^3$ extended over a collar, fixing the core.

Define the smooth satellite disk $E=D(a,\eta;S)\subset B^4$ to be the image of $D\subset U_0$ under the parameterized product map $U_0\xrightarrow{\sim} N(C)$ extending the identity on $S^1\times\disk^2\subset S^3$. By construction, $\partial E=J\subset S^3$ coincides pointwise with $\partial D$. Write $X_{\mathrm{pat}}=U_0\setminus\operatorname{int}\nu(D)$ for the pattern exterior and $Y=B^4\setminus\operatorname{int} N(C)$ for the companion exterior. Their intersection along the internal tube boundary is the solid torus $A=\disk^2\times S^1$, while $\partial Y=A\cup_{S^1\times S^1} B$, where $B=S^3\setminus\operatorname{int}(S^1\times\disk^2)\cong\disk^2\times S^1$ is the exterior of $U$ in $S^3$. Thus
\begin{equation}\label{eq:exterior-union}
  X_E = X_{\mathrm{pat}} \cup_A Y.
\end{equation}
When $S=S_0$ is the unknotted two-sphere spanning a standard core disk $C_0$, the companion exterior is $Y_0\cong S^1\times B^3$, so $X_D=X_{\mathrm{pat}}\cup_A Y_0$ attaches a product along $A$ (the two faces are $S^1$ times complementary boundary disks of $B^3$). In particular $A\hookrightarrow Y_0$ is a homotopy equivalence of a CW pair. Thus $X_{\mathrm{pat}}\hookrightarrow X_D$ is a homotopy equivalence identifying $\pi_1(X_{\mathrm{pat}},*)\cong P$. Under this identification, the oriented core $\{0\}\times S^1$ of $A$ represents $a\in P'$ in $\pi_1(X_{\mathrm{pat}})$ (by choice of $\eta$) and represents the companion meridian $u\in G=\pi_1(Y)$ in $\pi_1(Y)$ (orienting $S$ so the tube meridian matches $u$). Both $a\in P$ and $u\in G$ have infinite order (the latter because $u$ generates $G^{\mathrm{ab}}\cong\Z$), so $\pi_1(A)\cong\Z$ injects into both $P$ and $G$, and Seifert--van Kampen on~\eqref{eq:exterior-union} gives
\begin{equation}\label{eq:satellite-amalg}
  H=\pi_1(X_E,*)\;\cong\; P*_{a=u} G,\qquad P\cap G=\langle a\rangle=\langle u\rangle,\qquad i_E=j\circ i_D,
\end{equation}
where $j\colon P\hookrightarrow H$ is the first-factor inclusion. To verify the boundary factorization $i_E=j\circ i_D$, decompose $X_J$ along the torus $T_{U}=S^1\times S^1=\partial B$ as
\[
  X_J = \bigl((S^1\times\disk^2)\setminus\operatorname{int}\nu(J)\bigr) \cup_{T_U} B.
\]
Because the boundary torus $T_U$ already surjects onto $\pi_1(B)\cong\Z$, Seifert--van Kampen implies that $\pi_1\bigl((S^1\times\disk^2)\setminus\operatorname{int}\nu(J),*\bigr)\to\pi_1(X_J,*)$ is surjective. Every loop in $(S^1\times\disk^2)\setminus\operatorname{int}\nu(J)$ lies in $\partial X_{\mathrm{pat}}$ identically in $X_D$ and in $X_E$, so on a generating set of $\pi_1(X_J,*)$ the homomorphism $i_E$ agrees with $j\circ i_D$. Since $i_D$ is surjective onto $P$ and $j$ is injective, $\im(i_E)=j(P)$ and $\ker(i_E)=\ker(i_D)$.

Furthermore, the meridional abelianization $\mathrm{ab}_G\colon G\twoheadrightarrow\langle a\rangle\cong\Z$ sending $u\mapsto a$ agrees with $\mathrm{id}_P$ on $\langle u\rangle=\langle a\rangle$, hence defines a retraction $q\colon H=P*_{a=u} G\twoheadrightarrow P$ satisfying $q\circ j=\mathrm{id}_P$. Finally, because $u$ normally generates the two-knot group $G$ and $u=a\in P'\le H'$, the entire subgroup $G=\nc{u}_G$ lies inside the normal subgroup $H'\trianglelefteq H$.

\subsection{Least free-factor recovery and Proof of Theorem~\ref{thm:recovery-main}}\label{subsec:least-factor}

We now prove that $H'$---and with it the marked pair $(H,P)$---is canonically recoverable inside the derived subgroup after arbitrary local knotting.

\begin{lemma}[Unique least free factor]\label{lem:least-factor}
In the setting of~\eqref{eq:satellite-amalg}, identify $P$ and $G$ with their embedded images in $H=P*_{a=u} G$, and let $L$ be any group with an infinite cyclic subgroup $\langle m\rangle$ such that $H*_{\langle m\rangle} L\cong (H'*L')\rtimes\langle m\rangle$ as in~\eqref{eq:local-split}. Set $V=(H*_{\langle m\rangle} L)'=H'*L'$. For every free-product decomposition $V=F*F_1$ satisfying $P'\le F$, one has $H'\le F$. Consequently, $H'$ is the unique least free factor of $V$ (ordered by inclusion) containing $P'$.
\end{lemma}
\begin{proof}
Suppose $V=F*F_1$ with $P'\le F$. For each integer $k\in\Z$, set $G_k=m^k G m^{-k}$. Because $G\le H'$ and $H'\trianglelefteq H$ is normalized by $m\in P\le H$, we have $G_k\le H'\le V$ for every $k\in\Z$.

Let $\mathcal{T}$ be the Bass--Serre tree of the free product $V=F*F_1$~\cite[Chapter~I, \S 4]{Serre1980}, whose edge stabilizers are trivial and whose vertex stabilizers are the conjugates of $F$ and $F_1$ in $V$, and let $v_F\in V(\mathcal{T})$ be the vertex with stabilizer $F$. Restricting the action of $V$ on $\mathcal{T}$ to the subgroup $G_k\le V$ yields an action of $G_k$ on $\mathcal{T}$ with trivial edge stabilizers, in which the stabilizer of $v_F$ is $G_k\cap F$. Choosing a maximal tree in the quotient graph $G_k\backslash\mathcal{T}$ and lifting it to a tree of representatives in $\mathcal{T}$ containing $v_F$ exhibits $G_k$ as the free product of $G_k\cap F$, a family of conjugates of other vertex intersections, and a free group~\cite[Chapter~I, \S 5]{Serre1980} (the Kurosh subgroup theorem, taking the identity double-coset representative for $(G_k,F)$). Thus $G_k\cap F$ is a free factor of $G_k$, so we can write
\[
  G_k = (G_k\cap F) * K_k
\]
for some complementary subgroup $K_k\le G_k$.

Now observe that $m\in P$ normalizes $P'\trianglelefteq P$, while $a=u\in P'\cap G$. Hence
\[
  u_k := m^k u m^{-k} = m^k a m^{-k} \in G_k\cap P' \le G_k\cap F.
\]
Since $u$ normally generates $G$, its conjugate $u_k$ normally generates $G_k=m^k G m^{-k}$. Quotienting $G_k=(G_k\cap F)*K_k$ by the normal closure $\nc{G_k\cap F}_{G_k}$ projects isomorphically onto the complementary free factor $K_k$. But $u_k\in G_k\cap F$ forces $\nc{u_k}_{G_k}\le\nc{G_k\cap F}_{G_k}\le G_k$, so $G_k/\nc{G_k\cap F}_{G_k}=\{1\}$. Therefore $K_k=\{1\}$ and $G_k=G_k\cap F\le F$ for every $k\in\Z$.

Let $N\le H'$ be the subgroup generated by $P'$ together with $\bigcup_{k\in\Z} G_k$. Because $P'\le F$ and every $G_k\le F$, we have $N\le F$. Moreover, conjugation by $m^{\pm 1}$ preserves $P'$ and permutes the subgroups $\{G_k\}_{k\in\Z}$, while $P=\langle P',m\rangle$ (since $P/P'\cong\Z$ is generated by the image of the knot meridian $m$) and $H=\langle P,G_0\rangle=\langle N,m\rangle$. Because $N$ is normalized by $N$ and by $m$, $N$ is normal in $H$, and $H/N$ is generated by the image of $m$. Under the abelianization $\epsilon\colon H\twoheadrightarrow\Z$ ($\epsilon(m)=1$), both $P'\le H'$ and every $G_k\le H'$ map to $0$, so $N\le\ker\epsilon=H'$ while $\epsilon$ splits $H/N\cong\Z$, forcing $N=\ker\epsilon=H'$. Hence $H'\le F$. Since $V=H'*L'$ exhibits $H'$ itself as a free factor of $V$ containing $P'$, $H'$ is the unique least such free factor.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recovery-main}]
Part~(1) was established in~\eqref{eq:satellite-amalg} and the paragraph following it.

For~(2), Lemma~\ref{lem:meridional-split} identifies $V=\pi_1\bigl(B^4\setminus(E\# T)\bigr)'\cong H'*L'$ and $i_{E\# T}(\pi_1(S^3\setminus J))=j(P)$, and Lemma~\ref{lem:least-factor} shows that $H'$ is the unique least free factor of $V$ containing $j(P')=\lbrack j(P),j(P)\rbrack$. Now suppose $\Phi\colon (B^4,E_1\# T_1)\to (B^4,E_2\# T_2)$ is any homeomorphism of pairs (orientation-preserving or orientation-reversing), where $E_\alpha=D_\alpha(a_\alpha,\eta_\alpha;S_\alpha)$ ($\alpha\in\{1,2\}$) and $T_1,T_2\subset S^4$ are locally flat two-knots with groups $L_1,L_2$. Restricting $\Phi$ to the boundary pair $(S^3,\partial E_1)\to (S^3,\partial E_2)$ and to the open complements gives a commutative diagram of homeomorphisms
\[
\begin{array}{ccc}
  S^3\setminus\partial E_1 & \xrightarrow{\;\Phi|_{S^3\setminus\partial E_1}\;} & S^3\setminus\partial E_2 \\[4pt]
  \downarrow & & \downarrow \\[2pt]
  B^4\setminus(E_1\# T_1) & \xrightarrow{\qquad\Phi\qquad} & B^4\setminus(E_2\# T_2).
\end{array}
\]
Choosing a path in $B^4\setminus(E_2\# T_2)$ from the basepoint $*_2$ to $\Phi(*_1)$ yields an isomorphism $\varphi\colon \Gamma_1\xrightarrow{\sim}\Gamma_2$ between $\Gamma_\alpha=\pi_1\bigl(B^4\setminus(E_\alpha\# T_\alpha),*_\alpha\bigr)$ such that $\varphi\bigl(j_1(P_1)\bigr)=g\,j_2(P_2)\,g^{-1}$ for a single element $g\in\Gamma_2$. Composing $\varphi$ with inner conjugation $\mathrm{Ad}_{g^{-1}}$ on $\Gamma_2$ yields an isomorphism $\psi=\mathrm{Ad}_{g^{-1}}\circ\varphi\colon\Gamma_1\xrightarrow{\sim}\Gamma_2$ satisfying $\psi\bigl(j_1(P_1)\bigr)=j_2(P_2)$. Because the derived subgroups $V_\alpha=\Gamma_\alpha'$ and $j_\alpha(P_\alpha')=\lbrack j_\alpha(P_\alpha),j_\alpha(P_\alpha)\rbrack$ are functorial under isomorphisms of the marked pairs, $\psi$ restricts to an isomorphism $V_1\xrightarrow{\sim} V_2$ carrying $j_1(P_1')$ onto $j_2(P_2')$, and hence carrying free-product decompositions of $V_1$ bijectively to free-product decompositions of $V_2$. By uniqueness of the least free factor in Lemma~\ref{lem:least-factor}, $\psi\bigl(H_1'\bigr)=H_2'$. Since $j_\alpha(P_\alpha)$ contains the outer meridian $m_\alpha$ and $H_\alpha=\langle H_\alpha',\,m_\alpha\rangle=\langle H_\alpha',\,j_\alpha(P_\alpha)\rangle$, it follows that $\psi\bigl(H_1\bigr)=H_2$, restricting to an isomorphism of marked pairs $\bigl(H_1,j_1(P_1)\bigr)\xrightarrow{\sim}\bigl(H_2,j_2(P_2)\bigr)$.

For~(3), suppose $E\lk R$ for some locally flat homotopy-ribbon disk $R\subset B^4$ with complement group $Q=\pi_1(B^4\setminus R)=\im(i_R)$, meaning $(B^4,E\# T_1)\cong (B^4,R\# T_2)$ for some locally flat two-knots $T_1,T_2\subset S^4$ with groups $L_1,L_2$. Use the algebraic pair $(Q,Q)$ directly. Indeed, in $V_2=(Q*_{\langle m_2\rangle} L_2)'\cong Q'*L_2'$, the subgroup $Q'$ is itself a free factor containing the derived boundary image $Q'$, so $Q'$ is trivially the unique least free factor of $V_2$ containing $Q'$. The isomorphism $\psi$ of~(2) then maps $\bigl(H,j(P)\bigr)$ isomorphically onto $(Q,Q)$, forcing $j(P)=H$. In $H=P*_{a=u} G$, equality $P=H$ forces $G\le P$, whence $G=P\cap G=\langle u\rangle\cong\Z$, contradicting noncyclicity of $G$.
\end{proof}

\begin{remark}\label{rem:degenerate-axes}
Two controls explain the axis hypotheses.
\begin{enumerate}
\item If $a=1$, then identifying $u=1$ kills the normal generator $u$ of $G$, collapsing the pushout to $P*_{1=u} G\cong P$. This records only the group calculation.
\item For $a=m$ the amalgam is $P*_{\langle m\rangle}G$ and its derived group is $P'*G'$. The least factor containing $P'$ is now $P'$. In particular taking an actual local sum with a noncyclic companion gives this splitting and a disk locally equivalent to $D$. The geometric realization used for Proposition~\ref{prop:ordinary-unknot} is specified in its proof.
\end{enumerate}
\end{remark}

\section{Two distinct infinite families on a fixed Alexander-one ribbon boundary}\label{sec:families}

\subsection{A two-band ribbon disk with Baumslag group and $\Delta_J=1$}\label{subsec:twoband}

Consider Baumslag's one-relator group~\cite{Baumslag1969} defined in~\eqref{eq:baumslag-group}, given by
\[
  P = \bigl\langle a,t \;\big|\; b a b^{-1} = a^2 \bigr\rangle,\qquad b:=tat^{-1}.
\]
Here $b$ is an abbreviation for $tat^{-1}$. Viewing $b$ temporarily as an added generator with relation $tat^{-1}=b$ exhibits $P$ as a Higman--Neumann--Neumann (HNN) extension with stable letter $t$ over the Baumslag--Solitar base group $B_0=\langle a,b\mid bab^{-1}=a^2\rangle$, conjugating $\langle a\rangle\le B_0$ to $\langle b\rangle\le B_0$. In $B_0$, the affine action on $\R$ sending $a\mapsto (x\mapsto x+1)$ and $b\mapsto (x\mapsto 2x)$ satisfies $bab^{-1}(x)=2\bigl((x/2)+1\bigr)=x+2=a^2(x)$ and shows that both $\langle a\rangle$ and $\langle b\rangle$ are infinite cyclic, so $a\mapsto b$ defines an isomorphism $\langle a\rangle\xrightarrow{\sim}\langle b\rangle$. By Britton's lemma~\cite[Chapter~IV, Theorem~2.1]{LyndonSchupp1977}, the base $B_0$ embeds injectively into $P$. In particular, $a$ has infinite order in $P$.

In the abelianization $P^{\mathrm{ab}}$, the relation $bab^{-1}=a^2$ becomes $a=a^2$, killing $a$, while killing $a$ in $P$ leaves the free cyclic group $\langle t\rangle\cong\Z$. Thus $P^{\mathrm{ab}}\cong\Z$ is generated by the image of $t$, and $P'=\ker(P\to\langle t\rangle)=\nc{a}_P$. Because $a\in P'$ and $P'$ is normal in $P$, its conjugate $b=tat^{-1}$ also belongs to $P'$. Consequently,
\[
  a = a^2 a^{-1} = b a b^{-1} a^{-1} = \lbrack b,a\rbrack \in \lbrack P',P'\rbrack = P'',
\]
and since $P''\trianglelefteq P$ contains the normal generator $a$ of $P'$, we have $P'=P''$.

To realize $P$ geometrically as the exterior group of an explicit smooth ribbon disk $D\subset B^4$ with meridian $t$, set $T_i=a^i t a^{-i}$ for $i\in\Z$. Direct free-group expansion gives
\[
\begin{aligned}
  T_0 T_1^{-1} T_2 T_1^{-1} a^{-1}
  &= t\,(a t^{-1} a^{-1})\,(a^2 t a^{-2})\,(a t^{-1} a^{-1})\,a^{-1} \\
  &= (t a t^{-1})\,a\,(t a t^{-1})^{-1}\,a^{-2}
  = b a b^{-1} a^{-2}.
\end{aligned}
\]
Adjoining two redundant Wirtinger generators $y=T_1=ata^{-1}$ and $z=T_2=a^2 ta^{-2}=aya^{-1}$ turns the relator $bab^{-1}a^{-2}=1$ into $a=ty^{-1}zy^{-1}$. Eliminating $a$ in favor of the word $w:=ty^{-1}zy^{-1}$ gives the Tietze-isomorphic three-generator, two-relator presentation
\begin{equation}\label{eq:star-presentation}
  P \;\cong\; \bigl\langle t,y,z \;\big|\; y = w t w^{-1},\quad z = w^2 t w^{-2}\bigr\rangle,\qquad w=ty^{-1}zy^{-1}.
\end{equation}
(Conversely, in~\eqref{eq:star-presentation}, setting $a:=w$ gives $ata^{-1}=y$, $a^2 ta^{-2}=aya^{-1}=z$, and $a=T_0 T_1^{-1} T_2 T_1^{-1}=bab^{-1}a^{-1}$, recovering~\eqref{eq:baumslag-group}.)

To build $(B^4,D)$ from~\eqref{eq:star-presentation}, take an oriented three-component unlink $U_1\sqcup U_2\sqcup U_3\subset S^3$ bounding disjoint flat disks $\Delta_1\sqcup\Delta_2\sqcup\Delta_3$, fix a basepoint $*\in S^3\setminus (U_1\sqcup U_2\sqcup U_3)$, and choose disjoint whiskers $\alpha_1,\alpha_2,\alpha_3$ from $*$ to points on small peripheral tori around $U_1,U_2,U_3$ so that the corresponding based positive meridians freely generate $\pi_1\bigl(S^3\setminus(U_1\sqcup U_2\sqcup U_3),*\bigr)=F(t,y,z)$. Under the convention that a band core $\gamma$ running from the target peripheral torus $U_i$ ($i\in\{2,3\}$) to the source peripheral torus $U_1$ reads the conjugating word $\lbrack\alpha_i\gamma\alpha_1^{-1}\rbrack\in F(t,y,z)$, choose two distinct nearby feet on the first torus. Extend $\alpha_1$ separately to these feet by short arcs in that torus. They give the same based meridian since the peripheral group is abelian. With the appropriate extension used at each foot, choose two relative paths $\gamma_2$ (from $U_2$ to $U_1$) and $\gamma_3$ (from $U_3$ to $U_1$) reading $w$ and $w^2$, respectively. Choose distinct attachment intervals also on the first unlink component and use short disjoint radial end segments. By general position of one-manifolds in a three-manifold, perturb $\gamma_2$ and $\gamma_3$ relative to their endpoints to smooth disjoint embedded arcs in $S^3\setminus(U_1\sqcup U_2\sqcup U_3)$, thicken them to disjoint orientably attached bands $B_2,B_3$ fusing $U_1\sqcup U_2\sqcup U_3$ along a star tree into a single knot $J\subset S^3$, and push the unlink disks $\Delta_1,\Delta_2,\Delta_3$ inward below the band saddles in $B^4$ to obtain a smooth ribbon disk $D\subset B^4$ with three minima, two saddles, and zero maxima. The exterior $X_D$ has one zero-handle, three one-handles ($t,y,z$), and two band two-handles imposing $y=wtw^{-1}$ and $z=w^2tw^{-2}$, so $\pi_1(X_D,*)\cong P$ with outer meridian $m=t$ and commutator axis $a=w\in P'$. Fix one such geometric choice of bands once. No census diagram identification of $J$ is required.

\begin{lemma}[Ribbon Alexander modules and $\Delta_J=1$]\label{lem:alexander-one}
Let $D_0\subset B^4$ be a smooth ribbon disk with boundary $J_0=\partial D_0\subset S^3$, exterior group $P_0=\pi_1(X_{D_0})$, and meridional Laurent ring $\LL=\Z\lbrack t,t^{-1}\rbrack$.
\begin{enumerate}
\item If $H_1(X_{D_0};\LL)\cong P_0'/P_0''=0$, then $\Delta_{J_0}(t)=1$ (up to units $\pm t^k$ in $\LL$). In particular, the two-band ribbon disk $D$ constructed from~\eqref{eq:star-presentation} has nontrivial boundary knot $J$ with $\Delta_J(t)=1$.
\item Conversely, if $\Delta_{J_0}(t)$ is not a unit in $\LL$, then $P_0'$ contains an element of infinite order.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose a handle decomposition of the ribbon exterior $X_{D_0}$ with one zero-handle, $g$ one-handles, and $g-1$ two-handles (since $\chi(X_{D_0})=\chi(S^1)=0$). Lifting to the infinite cyclic cover $\widetilde{X}_{D_0}$ gives a finite free $\LL$-chain complex
\[
  0 \longrightarrow C_2 \xrightarrow{\;\partial_2\;} C_1 \xrightarrow{\;\partial_1\;} C_0 \longrightarrow 0
\]
of ranks $(g-1,g,1)$ with $H_0(X_{D_0};\LL)\cong\LL/(t-1)$ and $H_1(X_{D_0};\LL)\cong P_0'/P_0''$.

For~(1), assume $H_1(X_{D_0};\LL)=0$. Then $H_2(X_{D_0};\LL)=\ker\partial_2\le C_2$ is a submodule of a free module over the integral domain $\LL$, hence torsion-free, and over $\Q(t)$ the Euler characteristic $(g-1)-g+1=0$ together with $H_0\otimes_\LL\Q(t)=H_1\otimes_\LL\Q(t)=0$ forces $\dim_{\Q(t)}\bigl(H_2(X_{D_0};\LL)\otimes_\LL\Q(t)\bigr)=0$. Thus $H_2(X_{D_0};\LL)=0$. Consequently, the sequence $0\to C_2\xrightarrow{\partial_2} C_1\xrightarrow{\partial_1} C_0\to\LL/(t-1)\to 0$ is a free $\LL$-resolution of $H_0(X_{D_0};\LL)\cong\LL/(t-1)$. Because $\LL/(t-1)$ also admits the length-one free resolution $0\to\LL\xrightarrow{t-1}\LL\to\LL/(t-1)\to 0$, it has projective dimension~$1$ over $\LL$. The surjection $C_1\twoheadrightarrow\im\partial_1\cong\LL$ splits onto a projective module, making $\partial_2\colon C_2\xrightarrow{\sim}\ker\partial_1$ an isomorphism onto a direct summand of $C_1$, whence $\partial_2^*\colon\Hom_\LL(C_1,\LL)\to\Hom_\LL(C_2,\LL)$ is surjective and $H^2(X_{D_0};\LL)=0$. By Poincar\'e--Lefschetz duality on the compact orientable four-manifold $X_{D_0}$ (up to the bar involution $\bar{t}=t^{-1}$),
\[
  H_2(X_{D_0},\partial X_{D_0};\LL)\;\cong\;\overline{H^2(X_{D_0};\LL)}=0.
\]
From the exact pair sequence $H_2(X_{D_0},\partial X_{D_0};\LL)\to H_1(\partial X_{D_0};\LL)\to H_1(X_{D_0};\LL)=0$, we obtain $H_1(\partial X_{D_0};\LL)=0$. Now $\partial X_{D_0}=M_0(J_0)$ is zero-framed surgery on $J_0$, obtained by gluing a solid torus $S^1\times\disk^2$ to $X_{J_0}$ so that $\partial\disk^2$ glues to a Seifert longitude $\lambda_{J_0}\subset\partial X_{J_0}$ (which has linking number $0$ with $J_0$). The meridian maps to the generator of the deck group and is parallel, up to orientation, to the core of the filling solid torus. Thus the preimages of the torus and filling solid torus are both connected, respectively $\R\times S^1$ and $\R\times\disk^2$. The circle in the lifted torus is the lifted longitude. A Seifert surface lifts because every loop on it has zero linking number with $J_0$, as seen by pushing the loop off the surface. Consequently the longitude class already vanishes in the lifted knot exterior. In Mayer--Vietoris the left map
\[
 H_1(\R\times S^1)\longrightarrow H_1(\widetilde X_{J_0})\oplus 0
 \longrightarrow H_1(\widetilde M_0(J_0))\longrightarrow
 H_0(\R\times S^1)
\]
is zero, and the next map out of $H_0(\R\times S^1)$ is injective. Inclusion therefore identifies the two middle modules equivariantly. Hence the integral Alexander module $H_1(X_{J_0};\LL)$ vanishes, giving $\Delta_{J_0}(t)=1$ (normalized by $\Delta_{J_0}(1)=1$ and symmetry). For our disk $D$, $P'/P''=0$ gives $\Delta_J(t)=1$, while $i_D\colon\pi_1(X_J)\twoheadrightarrow P$ maps onto the nonabelian group $P$ ($a\ne 1$ in $P'$), so $\pi_1(X_J)\not\cong\Z$ and $J$ is nontrivial.

For~(2), repeating the exact same chain-complex and duality argument over the principal ideal domain $\Q\lbrack t,t^{-1}\rbrack$ shows that if $H_1(X_{D_0};\Q\lbrack t,t^{-1}\rbrack)\cong (P_0'/P_0'')\otimes_\Z\Q=0$, then $H_1(X_{J_0};\Q\lbrack t,t^{-1}\rbrack)=0$, so $\Delta_{J_0}(t)$ is a unit in $\Q\lbrack t,t^{-1}\rbrack$. Since $\Delta_{J_0}\in\LL$ satisfies $\Delta_{J_0}(1)=\pm 1$, any rational Laurent unit in $\LL$ with $|\Delta_{J_0}(1)|=1$ has the form $\pm t^k$, a unit in $\LL$. Thus a nonunit $\Delta_{J_0}(t)$ forces $(P_0'/P_0'')\otimes_\Z\Q\ne 0$, providing an element of $P_0'$ whose image in $P_0'/P_0''$ has infinite additive order and which therefore has infinite order in $P_0'$.
\end{proof}

\begin{lemma}[Finite and finite-dimensional linear rigidity of $P$ and its satellites]\label{lem:baumslag-blindness}
Let $P$ be Baumslag's group~\eqref{eq:baumslag-group}, and let $H=P*_{a=u} G$ be any amalgam with common infinite cyclic edge group in which $u$ normally generates $G$. For every finite group $F$, every field $k$ (of any characteristic) and integer $n\ge 1$, every homomorphism $\rho\colon H\to F$ or $\rho\colon H\to\GL_n(k)$ satisfies $\rho(a)=1$ and $\rho(G)=\{1\}$, hence factors uniquely through meridional abelianization $H\twoheadrightarrow H^{\mathrm{ab}}\cong\Z$ ($t\mapsto 1$).
\end{lemma}
\begin{proof}
Suppose first that $\rho_0\colon P\to F$ maps into a finite group $F$~\cite{Baumslag1969}. Let $r=\ord_F(\rho_0(a))\ge 1$. Because $b=tat^{-1}$ is conjugate to $a$, $\ord_F(\rho_0(b))=r$ as well, while $\rho_0(b)\rho_0(a)\rho_0(b)^{-1}=\rho_0(a)^2$ implies $\ord_F(\rho_0(a))=\ord_F(\rho_0(a)^2)$, forcing $r$ to be odd. Iterating conjugation by $\rho_0(b)$ $r$ times gives
\[
  \rho_0(a) = \rho_0(b)^r\,\rho_0(a)\,\rho_0(b)^{-r} = \rho_0(a)^{2^r},
\]
so $2^r\equiv 1\pmod{r}$. If $r>1$, let $\ell$ be the smallest prime divisor of $r$ ($\ell\ge 3$ since $r$ is odd). Then $2^r\equiv 1\pmod{\ell}$, so $d:=\ord_{(\Z/\ell\Z)^\times}(2)$ satisfies $d>1$ (as $2\not\equiv 1\pmod{\ell}$) and divides $\gcd(r,\ell-1)$. Any prime divisor of $d$ would then divide $r$ and be strictly smaller than $\ell$, contradicting minimality of $\ell$. Thus $r=1$ and $\rho_0(a)=1$.

Next let $\rho_0\colon P\to\GL_n(k)$ be any homomorphism over a field $k$. Because $P=\langle a,t\rangle$ is finitely generated, its image $\Gamma=\rho_0(P)\le\GL_n(k)$ is a finitely generated linear group over a field, hence residually finite by Mal'cev's theorem~\cite{Malcev1940} (see~\cite[p.~1 and the proof on p.~7]{Nica2013} for an exposition in arbitrary characteristic). For every finite quotient $\pi\colon\Gamma\twoheadrightarrow F$, the first paragraph gives $\pi(\rho_0(a))=1$. Since the intersection of kernels of finite quotients of $\Gamma$ is $\{1\}$, we have $\rho_0(a)=1$ in $\GL_n(k)$.

Finally, for any homomorphism $\rho$ from $H=P*_{a=u} G$ into $F$ or $\GL_n(k)$, restricting to $P$ gives $\rho(u)=\rho(a)=1$. Since $G=\nc{u}_G$, it follows that $\rho(G)=\{1\}$, so $\rho$ factors through $H/\nc{G,a}_H\cong P/\nc{a}_P=\langle t\rangle\cong\Z$, uniquely because $t$ maps to the generator of $H^{\mathrm{ab}}\cong\Z$.
\end{proof}

\subsection{Exterior comparison maps, local coefficients, and the Bass--Serre kernel}\label{subsec:local-coeff}

Return to the general satellite decomposition $X_E=X_{\mathrm{pat}}\cup_A Y$ of~\eqref{eq:exterior-union}, compared against the reference exterior $X_D=X_{\mathrm{pat}}\cup_A Y_0$ where $Y_0\cong S^1\times B^3$. Recall $\partial Y=A\cup_{T_U} B$ and $\partial Y_0=A\cup_{T_U} B$, both homeomorphic to $S^1\times S^2$. The identity map $\mathrm{id}_{\partial Y}\colon\partial Y\to\partial Y_0$ carries the fundamental cohomology generator of $H^1(Y_0;\Z)\xrightarrow{\sim} H^1(\partial Y_0;\Z)\cong\Z$ to the meridional generator of $H^1(\partial Y;\Z)$, which extends uniquely to the meridional abelianization class in $H^1(Y;\Z)\cong\Z$. Because $Y_0\cong S^1\times B^3$ is an Eilenberg--MacLane space $K(\Z,1)$, obstruction theory (or classifying maps to $S^1$) extends $\mathrm{id}_{\partial Y}$ to a continuous map $g_Y\colon Y\to Y_0$ inducing abelianization $G\twoheadrightarrow\Z$ ($u\mapsto 1$) on $\pi_1$, which we adjust on a boundary collar so $g_Y|_{\partial Y}=\mathrm{id}_{\partial Y}$ strictly. Gluing $\mathrm{id}_{X_{\mathrm{pat}}}$ on $X_{\mathrm{pat}}$ to $g_Y$ on $Y$ along $A$ (with $B\subset X_J$ also fixed pointwise) yields a relative map of pairs
\begin{equation}\label{eq:comparison-map}
  f\colon (X_E,X_J)\longrightarrow (X_D,X_J),\qquad f|_{X_J}=\mathrm{id}_{X_J},
\end{equation}
inducing the retraction $q\colon H=P*_{a=u} G\twoheadrightarrow P$ on fundamental groups.

\begin{lemma}[Twisted homology comparison and the $\ker q$ obstruction]\label{lem:coeff-comparison}
Let $f\colon (X_E,X_J)\to (X_D,X_J)$ be the exterior comparison map~\eqref{eq:comparison-map} for $E=D(a,\eta;S)$ with $H=P*_{a=u} G$ and retraction $q\colon H\twoheadrightarrow P$.
\begin{enumerate}
\item \emph{(Axis-trivial coefficients.)} For every local coefficient system $\mathcal{M}$ on $X_D$ (right $\Z\lbrack P\rbrack$-module, converting left actions by inversion) on which $a\in P$ acts as the identity, $f$ induces homology isomorphisms $f_*\colon H_i(X_E;q^*\mathcal{M})\to H_i(X_D;\mathcal{M})$ for all $i\ge 0$.
\item \emph{(Perfect companion derived subgroup.)} If $G'=G''$, then for \emph{every} $i\ge 0$ and \emph{every} local coefficient system $\mathcal{M}$ on $X_D$, the induced map $f_*\colon H_i(X_E;q^*\mathcal{M})\to H_i(X_D;\mathcal{M})$ is an isomorphism.
\item \emph{(Bass--Serre structure of $\ker q$.)} In general, the kernel of $q\colon H\twoheadrightarrow P$ decomposes as a free product of conjugates of $G'$ indexed by left cosets of $\langle a\rangle$ in $P$, giving
\begin{equation}\label{eq:ker-q-free-product}
  \ker q \;\cong\; \operatorname*{\ast}_{g\langle a\rangle\in P/\langle a\rangle} g G' g^{-1}.
\end{equation}
Consequently, for the universal right $\Z\lbrack P\rbrack$-module $\mathcal{M}=\Z\lbrack P\rbrack$,
\begin{equation}\label{eq:universal-pullback-h1}
  H_1\bigl(X_E;\,q^*\Z\lbrack P\rbrack\bigr) \cong (\ker q)^{\mathrm{ab}} \cong \bigoplus_{P/\langle a\rangle} G'/G'',
  \quad H_1\bigl(X_D;\,\Z\lbrack P\rbrack\bigr) = 0,
\end{equation}
so the all-coefficients conclusion of~\textup{(2)} fails whenever $G'\ne G''$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), if $a$ acts trivially on $\mathcal{M}$, then because $q(G)=\langle a\rangle$, the systems $q^*\mathcal{M}$ on $Y$ and $\mathcal{M}$ on $Y_0$ restrict there and on $A$ to the constant coefficient system with fiber $M_0$ (the underlying abelian group of $\mathcal{M}$). By Alexander duality in $S^4$, $H_*(Y;\Z)\cong H_*(S^4\setminus S;\Z)\cong H_*(S^1;\Z)\cong H_*(Y_0;\Z)$, and $A\simeq S^1$ carries the meridional generator on both sides, so the universal coefficient theorem shows that $A\hookrightarrow Y$ and $A\hookrightarrow Y_0$ both induce homology isomorphisms with constant coefficients $M_0$ in every degree. By excision, $H_*(X_E,X_{\mathrm{pat}};q^*\mathcal{M})\cong H_*(Y,A;M_0)=0$ and $H_*(X_D,X_{\mathrm{pat}};\mathcal{M})\cong H_*(Y_0,A;M_0)=0$, so both inclusions $X_{\mathrm{pat}}\hookrightarrow X_E$ and $X_{\mathrm{pat}}\hookrightarrow X_D$ induce homology isomorphisms in every degree. Since $f|_{X_{\mathrm{pat}}}$ equals $X_{\mathrm{pat}}\hookrightarrow X_D$, $f_*$ is an isomorphism in every degree.

For~(2), assume $G'=G''$, and fix a finite simplicial or CW decomposition of the compact orientable four-manifold triad $(Y;A,B)$ ($\partial Y=A\cup_{T_U} B$). Let $\LL=\Z\lbrack t,t^{-1}\rbrack$ act on the infinite cyclic cover $\widetilde{Y}\to Y$ associated to $G\twoheadrightarrow\Z$ ($u\mapsto t$). Because the core circles of both solid tori $A$ and $B$ represent the companion meridian $u$ mapping to $1\in\Z$, their preimages $\widetilde{A}\subset\widetilde{Y}$ and $\widetilde{B}\subset\widetilde{Y}$ are single connected copies of $\disk^2\times\R$, hence contractible. In the homology exact sequence of $(\widetilde{Y},\widetilde{A})$ over $\Z$, contractibility of $\widetilde{A}$, connectedness of $\widetilde{Y}$, and $H_1(\widetilde{Y};\Z)\cong G'/G''=0$ give
\[
\begin{aligned}
  H_0(Y,A;\LL)&=H_0(\widetilde{Y},\widetilde{A};\Z)=0,\\
  H_1(Y,A;\LL)&=H_1(\widetilde{Y},\widetilde{A};\Z)\cong H_1(\widetilde{Y};\Z)=0,
\end{aligned}
\]
and identically $H_0(Y,B;\LL)=H_1(Y,B;\LL)=0$.

Consider the bounded finitely generated free $\LL$-chain complex $C_*=C_*(Y,A;\LL)$ concentrated in degrees $0\le i\le 4$. Because $H_0(C_*)=0$, $\partial_1\colon C_1\twoheadrightarrow C_0$ splits onto the free module $C_0$, writing $C_1=Z_1\oplus S_0$ with $S_0\cong C_0$ free and $Z_1=\ker\partial_1$ finitely generated projective over $\LL$. Because $H_1(C_*)=0$, $\partial_2\colon C_2\twoheadrightarrow Z_1$ splits onto the projective module $Z_1$, writing $C_2=Z_2\oplus S_1$ with $S_1\cong Z_1$ and $Z_2=\ker\partial_2$ finitely generated projective over $\LL$. Splitting off the acyclic summands $S_0\xrightarrow{\sim} C_0$ and $S_1\xrightarrow{\sim} Z_1$, $C_*$ is $\LL$-chain homotopy equivalent to the projective complex $0\to C_4\xrightarrow{\partial_4} C_3\xrightarrow{\partial_3} Z_2\to 0$ concentrated in degrees $2,3,4$. Applying the same reduction to $C_*(Y,B;\LL)$ replaces it up to $\LL$-chain homotopy by a finitely generated projective complex $0\to Q_4\to Q_3\to Q_2\to 0$ in degrees $2,3,4$. Dualizing $\Hom_\LL(Q_*,\LL)$ gives $H^0(Y,B;\LL)=H^1(Y,B;\LL)=0$ and exhibits $H^2(Y,B;\LL)\le\Hom_\LL(Q_2,\LL)$ as a submodule of a projective (hence $\LL$-torsion-free) module. By Poincar\'e--Lefschetz triad duality on $(Y;A,B)$ (up to the bar involution),
\[
  H_i(Y,A;\LL)\;\cong\;\overline{H^{4-i}(Y,B;\LL)}\qquad (0\le i\le 4).
\]
Hence $H_4(Y,A;\LL)=H_3(Y,A;\LL)=0$, and $H_2(Y,A;\LL)$ is $\LL$-torsion-free. Since $\chi(Y,A)=\chi(Y)-\chi(A)=\chi(S^1)-\chi(S^1)=0$, tensoring $C_*$ with $\Q(t)$ and using vanishing of $H_i(Y,A;\LL)$ for all $i\ne 2$ forces $\dim_{\Q(t)}\bigl(H_2(Y,A;\LL)\otimes_\LL\Q(t)\bigr)=0$, whence $H_2(Y,A;\LL)=0$ by torsion-freeness. Thus $0\to C_4\xrightarrow{\partial_4} C_3\xrightarrow{\partial_3} Z_2\to 0$ is an acyclic complex of projective $\LL$-modules ($\partial_3$ splits onto projective $Z_2$, and $\partial_4$ maps $C_4$ isomorphically onto $\ker\partial_3$), so $C_*(Y,A;\LL)$ is $\LL$-chain contractible.

Now let $\mathcal{M}$ be an arbitrary $\Z\lbrack P\rbrack$-module on $X_D$. Because $q|_G\colon G\twoheadrightarrow\langle a\rangle$ sends $u\mapsto a$, the restriction of $q^*\mathcal{M}$ to $(Y,A)$ is obtained from $\LL$ via the ring homomorphism $\LL\to\Z\lbrack P\rbrack$ ($t\mapsto a$), so $C_*(Y,A;q^*\mathcal{M})\cong \mathcal{M}\otimes_\LL C_*(Y,A;\LL)$. An additive $\LL$-chain contraction of $C_*(Y,A;\LL)$ remains a chain contraction after applying $\mathcal{M}\otimes_\LL -$, with no flatness requirement on $\mathcal{M}$. Thus $H_*(Y,A;q^*\mathcal{M})=0$ (and trivially $H_*(Y_0,A;\mathcal{M})=0$ since $A\hookrightarrow Y_0$ is a homotopy equivalence), so excision and the pair sequence show that $X_{\mathrm{pat}}\hookrightarrow X_E$, $X_{\mathrm{pat}}\hookrightarrow X_D$, and therefore $f\colon X_E\to X_D$ induce homology isomorphisms in every degree.

For~(3), let $\mathcal{T}_0$ be the Bass--Serre tree of the amalgam $H=P*_{a=u} G$, with two $H$-orbits of vertices $H/P$, $H/G$, and edge set $H/\langle u\rangle$. Set $K=\ker(q\colon H\twoheadrightarrow P)$. Because $q|_P=\mathrm{id}_P$, we have $K\cap P=\{1\}$ (and in particular $K\cap\langle u\rangle=\{1\}$), while $H=K\rtimes P$ ($P$ is a set of coset representatives for $K\backslash H$). The restriction of the $\mathcal{T}_0$-action to $K$ has the following stabilizers and orbits.
\begin{itemize}
\item Every edge stabilizer in $K$ is conjugate to $K\cap\langle u\rangle=\{1\}$ (trivial).
\item Every $P$-vertex stabilizer in $K$ is conjugate to $K\cap P=\{1\}$, and $K$ acts simply transitively on $H/P=KP/P$ (a single central vertex in $K\backslash\mathcal{T}_0$ with trivial stabilizer).
\item On $H/G$, double cosets $K\backslash H/G$ correspond via $H=KP$ to $P/(P\cap G)=P/\langle a\rangle$. For a coset representative $g\in P$, the $K$-stabilizer of $gG$ is $K\cap gGg^{-1}=g(K\cap G)g^{-1}=gG'g^{-1}$ (since $q|_G\colon G\twoheadrightarrow\langle a\rangle$ has kernel $G'$). Moreover, in $K\backslash\mathcal{T}_0$, each leaf vertex $KgG$ is connected to the unique central vertex $KP$ by a single edge class $Kg\langle u\rangle$ (since $K\backslash H/\langle u\rangle\cong P/\langle a\rangle$).
\end{itemize}
Hence $K\backslash\mathcal{T}_0$ is a tree (a star with center $KP$ and leaves indexed by $P/\langle a\rangle$), so Bass--Serre structure theory~\cite[Chapter~I, \S 5]{Serre1980} yields~\eqref{eq:ker-q-free-product}. Finally, by covering-space homology identification, $H_1(X_D;\Z\lbrack P\rbrack)=H_1(\widetilde{X}_D^{\mathrm{univ}};\Z)=0$ because the universal cover of $X_D$ is simply connected, whereas $q^*\Z\lbrack P\rbrack$ on $X_E$ computes the integral homology of the regular $P$-cover $\widehat{X}_E\to X_E$ associated to $q\colon\pi_1(X_E)\twoheadrightarrow P$, whose fundamental group is $\pi_1(\widehat{X}_E)=\ker q$. Thus $H_1(X_E;q^*\Z\lbrack P\rbrack)\cong H_1(\widehat{X}_E;\Z)\cong (\ker q)^{\mathrm{ab}}\cong\bigoplus_{P/\langle a\rangle} G'/G''$.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:prime-family} and Theorem~\ref{thm:icosahedral-family}}\label{subsec:family-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:prime-family}]
Let $(D,J,P,a)$ be the nontrivial $\Delta_J(t)=1$ two-band ribbon disk constructed in Subsection~\ref{subsec:twoband} (Lemma~\ref{lem:alexander-one}(1)), and for each odd prime $p$ let $S_p\subset S^4$ be the smooth $2$-twist spin of the $(2,p)$ torus knot $K_{2,p}\subset S^3$. Write $M_p=\Sigma_2(K_{2,p})$ for the double branched cover and $N_p=M_p\setminus\operatorname{int} B^3$. By Zeeman's twist-spinning theorem~\cite[Main Theorem, parts~1--2, and Lemma~6]{Zeeman1965}, the open complement $S^4\setminus S_p$ fibers over $S^1$ with fiber $\operatorname{int}N_p$ and fiber closure homeomorphic to $N_p$. A collar and van Kampen on reattaching the ball along $S^2$ give $\pi_1(\operatorname{int}N_p)\cong\pi_1(N_p)\cong\pi_1(M_p)$. This group is $C_p$. To see this directly, note that $\pi_1(S^3\setminus K_{2,p})/\nc{\mu^2}$ is generated by two involutory strand meridians $x,y$ ($x^2=y^2=1$). Each positive crossing sends $(x,y)\mapsto (xyx,x)$, fixing $r=xy$ and multiplying both entries on the left by $r$, so the $p$-crossing braid closure imposes $(r^p x,r^p y)=(x,y)$, i.e.\ $r^p=1$, identifying the meridian-square quotient with the dihedral group $D_{2p}=\langle r\rangle\rtimes\langle x\rangle\cong C_p\rtimes C_2$ and the two-fold branched-cover group (the parity kernel) with $\langle r\rangle\cong C_p$. Thus $G_p=\pi_1(S^4\setminus S_p)\cong C_p\rtimes\langle u_p\rangle\cong C_p\rtimes\Z$, where conjugation by $u_p$ acts on $C_p$ by inversion. Indeed the action has square one by the monodromy description (changing the lift only gives an inner automorphism of $C_p$). The identity would leave $C_p$ in the abelianization, and the only other square root of $1$ modulo the odd prime $p$ is $-1$.

Form $D_p=D(a,\eta;S_p)$ with group $H_p=P*_{a=u_p} G_p$. Since $G_p$ has nontrivial $p$-torsion, $G_p\not\cong\Z$, so Theorem~\ref{thm:recovery-main}(3) establishes~$(-)$ in~\eqref{eq:promise} for every $D_p$. In the Bass--Serre tree of $H_p=P*_{a=u_p} G_p$, edge stabilizers are conjugates of $\langle u_p\rangle\cong\Z$ (torsion-free), so every nontrivial finite-order element of $H_p$ fixes a unique vertex~\cite[Chapter~I, \S 4]{Serre1980}, hence lies in a conjugate of $P$ or a conjugate of $G_p$ (and never in their intersection $\langle u_p\rangle$). Consequently, in the marked pair $(H_p,P)$ (writing $P$ for $j_p(P)$), the set of prime orders of torsion elements of $H_p$ not conjugate into $P$ is precisely $\{p\}$ (even irrespective of whether $P$ is torsion-free, though here $P$ is a torsion-free one-relator group). By Theorem~\ref{thm:recovery-main}(2), any local equivalence $D_p\lk D_q$ induces an isomorphism $(H_p,P)\xrightarrow{\sim}(H_q,P)$, which must preserve the set of prime torsion orders in $H_\bullet$ outside conjugates of $P$, forcing $p=q$ and proving~(1).

Assertion~(2) follows immediately from Theorem~\ref{thm:recovery-main}(1) and Lemma~\ref{lem:baumslag-blindness}. For~(3), Lemma~\ref{lem:coeff-comparison}(1) gives homology isomorphisms in every degree for every local system on $X_D$ on which $a$ acts trivially (which by Lemma~\ref{lem:baumslag-blindness} includes every finite-group module and every finite-dimensional linear representation over any field). Finally, $G_p'=\langle r\rangle\cong C_p$ is abelian, so $G_p'/G_p''\cong C_p$. Since $P/\langle a\rangle$ is nonempty (in fact infinite), Lemma~\ref{lem:coeff-comparison}(3) yields~\eqref{eq:prime-kernel-failure}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:icosahedral-family}]
Let $S_{\mathrm{ico}}\subset S^4$ be the smooth $5$-twist-spun trefoil. By Zeeman's fibration theorem~\cite[Main Theorem, Corollary~1 and Lemma~6]{Zeeman1965}, the fiber of the open complement is the interior of the punctured $5$-fold cyclic branched cover of the trefoil. As above, its fundamental group is that of the closed cover, the Poincar\'e homology three-sphere. This group is the binary icosahedral group $I^*\cong\SL_2(\F_5)$ of order $120$~\cite[\S 15.1, pp.~295--296]{Hillman2002}. Two elementary properties of $I^*=\SL_2(\F_5)$ follow directly.
\begin{itemize}
\item \emph{$I^*$ is perfect ($\lbrack I^*,I^*\rbrack=I^*$).} In $\SL_2(\F_5)$, take $D_0=\mathrm{diag}(2,3)$ ($2\cdot 3=6\equiv 1\pmod 5$). For every $c\in\F_5$,
\[
  D_0\begin{pmatrix}1&c\\ 0&1\end{pmatrix}D_0^{-1}\begin{pmatrix}1&-c\\ 0&1\end{pmatrix}
  = \begin{pmatrix}1&4c-c\\ 0&1\end{pmatrix}
  = \begin{pmatrix}1&3c\\ 0&1\end{pmatrix},
\]
and similarly $\lbrack D_0^{-1},E_{21}(c)\rbrack=E_{21}(3c)$. Since $3\in\F_5^\times$ is invertible and upper and lower elementary transvections generate $\SL_2(\F_5)$, every generator of $I^*$ is a commutator.
\item \emph{$-I_2$ is the unique element of order~$2$ in $I^*$.} If $X\in\SL_2(\F_5)$ satisfies $X^2=I_2$, its minimal polynomial divides $T^2-1=(T-1)(T+1)$ over $\F_5$ ($\mathrm{char}\,\F_5=5\ne 2$), so $X$ is diagonalizable over $\F_5$ with eigenvalues in $\{\pm 1\}$. The condition $\det(X)=1$ excludes $\mathrm{diag}(1,-1)$, leaving $X=I_2$ (order~$1$) and $X=-I_2$ (order~$2$).
\end{itemize}
Thus $G_{\mathrm{ico}}=\pi_1(S^4\setminus S_{\mathrm{ico}})\cong I^*\rtimes\Z$ has derived subgroup $G_{\mathrm{ico}}'=I^*$ (since $I^*$ is perfect and $G_{\mathrm{ico}}/I^*\cong\Z$ is abelian). For the $r$-fold connected sum $S^{(r)}=\#^r S_{\mathrm{ico}}$, puncturing the first sphere in a standard patch and iterating Lemma~\ref{lem:meridional-split} ($r-1$ times) gives
\[
  G^{(r)}=\pi_1\bigl(S^4\setminus S^{(r)}\bigr) \;\cong\; \bigl(\underbrace{I^**\dots*I^*}_{r\text{ copies}}\bigr)\rtimes\langle u\rangle,
\]
whose derived subgroup $(G^{(r)})'\cong *_{i=1}^r I^*$ is a free product of $r$ perfect groups, hence perfect. Thus $(G^{(r)})''=(G^{(r)})'$.

For~(1), let $D_0\subset B^4$ be any smooth homotopy-ribbon disk with infinite-order $a_0\in P_0'$ (by Lemma~\ref{lem:alexander-one}(2), this includes every smooth ribbon disk with nonunit $\Delta_{\partial D_0}$), and form $E_r=D_0(a_0,\eta_0;S^{(r)})$. Since $G^{(r)}$ contains $I^*$ ($|I^*|=120$), $G^{(r)}$ is noncyclic, so Theorem~\ref{thm:recovery-main}(1),(3) gives $\ker(i_{E_r})=\ker(i_{D_0})$ and property~$(-)$ in~\eqref{eq:promise}. By associativity of amalgamated pushouts along $\langle u\rangle$,
\[
  H^{(r)} = P_0 *_{a_0=u} G^{(r)} \;\cong\; P_0 *_{a_0=u_1} G_{\mathrm{ico},1} *_{a_0=u_2} \dots *_{a_0=u_r} G_{\mathrm{ico},r}
\]
is the fundamental group of a star of groups with central vertex group $P_0$, $r$ distinct leaf vertex groups $G_{\mathrm{ico},\nu}\cong I^*_\nu\rtimes\langle u_\nu\rangle$ ($1\le\nu\le r$), and infinite cyclic edge groups $\langle a_0\rangle=\langle u_\nu\rangle\cong\Z$. In the Bass--Serre tree $\mathcal{T}_r$ of this star of groups, all edge stabilizers are torsion-free, so every involution $x\in H^{(r)}$ ($\ord(x)=2$) fixes a unique vertex of $\mathcal{T}_r$. Conjugation transports this fixed vertex~\cite[Chapter~I, \S 4]{Serre1980}. An involution $x\in H^{(r)}$ fails to lie in any conjugate of $P_0$ if and only if its unique fixed vertex lies in one of the $r$ distinct leaf orbits $H^{(r)}\cdot v_\nu$ ($1\le\nu\le r$). In each leaf group $G_{\mathrm{ico},\nu}\cong I^*_\nu\rtimes\Z$, every torsion element lies in $\ker(G_{\mathrm{ico},\nu}\to\Z)=I^*_\nu$, which contains a \emph{unique} involution $z_\nu$ ($-I_2\in\SL_2(\F_5)$), central in $G_{\mathrm{ico},\nu}$. Therefore each leaf orbit $1\le\nu\le r$ contributes \emph{exactly one} $H^{(r)}$-conjugacy class of involutions in $H^{(r)}$ outside conjugates of $P_0$ (namely the $H^{(r)}$-conjugacy class of $z_\nu$, and if $z_\nu$ were $H^{(r)}$-conjugate to $z_\mu$, the uniqueness of fixed vertices in $\mathcal{T}_r$ would put $v_\nu$ and $v_\mu$ in the same $H^{(r)}$-orbit, forcing $\nu=\mu$). Thus $r$ equals the number of $H^{(r)}$-conjugacy classes of involutions in $H^{(r)}$ not conjugate into $P_0$, an intrinsic invariant of the marked pair $(H^{(r)},P_0)$ that requires no torsion-freeness assumption on $P_0$. By Theorem~\ref{thm:recovery-main}(2), $E_r\not\lk E_s$ whenever $r\ne s$.

Because $(G^{(r)})''=(G^{(r)})'$, Lemma~\ref{lem:coeff-comparison}(2) proves that $f^{(r)}$ induces homology isomorphisms in every degree for every local coefficient system pulled back from $X_{D_0}$. Furthermore, by Lemma~\ref{lem:coeff-comparison}(3), $\ker q^{(r)}$ is a free product of conjugates of $(G^{(r)})'$, hence perfect ($\lbrack\ker q^{(r)},\ker q^{(r)}\rbrack=\ker q^{(r)}$). By transfinite induction on ordinals $\alpha$, $\ker q^{(r)}\le (H^{(r)})^{(\alpha)}$ for every ordinal $\alpha$ (using $\ker q^{(r)}=\lbrack\ker q^{(r)},\ker q^{(r)}\rbrack\le\lbrack (H^{(r)})^{(\alpha)},(H^{(r)})^{(\alpha)}\rbrack=(H^{(r)})^{(\alpha+1)}$ at successor steps and set intersection at limit ordinals), and since quotienting by a contained normal subgroup commutes with intersections of subgroups containing it, $q^{(r)}$ induces isomorphisms $H^{(r)}/(H^{(r)})^{(\alpha)}\xrightarrow{\sim} P_0/P_0^{(\alpha)}$ for all ordinals $\alpha$.

For~(2), specializing $(D_0,J_0,P_0,a_0)=(D,J,P,a)$ adds the representation-factorization conclusions of Lemma~\ref{lem:baumslag-blindness}. Finally, for every $r\ge 1$ and every odd prime $p$, $(H^{(r)},P)$ has $r\ge 1$ conjugacy classes of involutions outside conjugates of $P$, whereas $(H_p,P)$ in Theorem~\ref{thm:prime-family} has $0$ (every non-$P$-conjugate torsion element of $H_p$ has odd prime order $p$), so Theorem~\ref{thm:recovery-main}(2) implies $E_r\not\lk D_p$.
\end{proof}

\begin{remark}[Why arbitrary seeds require companion filtering for representation uniqueness]\label{rem:extension-counterexample}
When $P_0$ has nonabelian finite quotients, merely choosing $a_0\in P_0'$ of infinite order does \emph{not} force finite-group homomorphisms on $P_0*_{a_0=u} G$ to factor through $q\colon P_0*_{a_0=u} G\twoheadrightarrow P_0$. For an algebraic example, take $P_0=\langle a,t\mid tat^{-1}=a^2\rangle\cong\mathrm{BS}(1,2)$ (where $a=tat^{-1}a^{-1}\in P_0'$ has infinite order) and the braid presentation $G=\langle u,v\mid uvu=vuv\rangle$. Define $\rho_0\colon P_0\to S_4$ by $\rho_0(a)=(1\;2\;3)$ and $\rho_0(t)=(1\;2)$, which satisfies $(1\;2)(1\;2\;3)(1\;2)=(1\;3\;2)=(1\;2\;3)^2$. Across the amalgamation $a=u$, $\rho_0$ extends to $P_0*_{a=u} G\to S_4$ not only via $q$ ($v\mapsto (1\;2\;3)$), but also by three non-factored assignments including $v\mapsto (1\;4\;2)$, since
\[
  (1\;2\;3)(1\;4\;2)(1\;2\;3) = (1\;2)(3\;4) = (1\;4\;2)(1\;2\;3)(1\;4\;2).
\]
There are also non-factored extensions for the actual companions of Theorem~\ref{thm:icosahedral-family}(1). Choose the one-band ribbon seed with group $P_0=\langle x,y\mid xyx=yxy\rangle$, realized as in Subsection~\ref{subsec:twoband} by two minima and the band $y=(xy)x(xy)^{-1}$. Set $a_0=x^6(xy)^{-3}\in P_0'$. The integral determinant-one matrices
\[
 x\longmapsto\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 y\longmapsto\begin{pmatrix}1&0\\-1&1\end{pmatrix}
\]
satisfy the braid relation and send $a_0$ to the negative of the upper unipotent with upper entry $6$, of infinite order. Let $h$ be the order of the meridional automorphism of $I^*$ in $G_{\mathrm{ico}}$. In the finite image $A$ of $P_0$ modulo $6h$, the order $d$ of the image of $a_0$ is divisible by $h$, by inspection of the upper entry of its $d$-th power. Thus $G_{\mathrm{ico}}$ maps onto $B=I^*\rtimes C_d$ with $u$ of order $d$ and $I^*$ surviving. On $|A||B|$ letters take $|B|$ copies of the regular action of $A$ and $|A|$ copies of that of $B$. The images of $a_0$ and $u$ are both products of cycles all of length $d$. Conjugate the latter action to identify the two permutations. The resulting map of the amalgam retains $I^*$, so cannot factor through $q$. For additional leaves extend via their abelianizations. This explains the need for an extra argument in Section~\ref{sec:filter}.
\end{remark}

\section{Filtering a computable companion family}\label{sec:filter}

Throughout Sections~\ref{sec:filter}--\ref{sec:logic} (except where purely algebraic lemmas are stated independently), we assume Hypothesis~\ref{hyp:ES}.

Fix a standard acceptable G\"odel numbering of deterministic one-input programs (or Turing machines), write $W_e\subseteq\N$ for the domain of program~$e$, and let $K=\{k\in\N : 0\in W_k\}$ be the halting set on empty/zero input. Define the two-generator recursively presented group
\begin{equation}\label{eq:gamma-k}
  \Gamma_K = \bigl\langle b,s \;\big|\; g_i = 1 \;\; (i\ge 1,\; i-1\in K)\bigr\rangle,
  \quad g_i := \lbrack b,s^i b s^{-i}\rbrack.
\end{equation}
We verify that $g_i\ne 1$ in $\Gamma_K$ whenever $i-1\notin K$. Let $B_K$ be the right-angled graph group generated by $\{b_j : j\in\Z\}$ subject solely to the commutation relations $\lbrack b_j,b_{j+m}\rbrack=1$ for all $j\in\Z$ and all $m\ge 1$ with $m-1\in K$. The index shift $\sigma(b_j)=b_{j+1}$ preserves the defining relations of $B_K$, hence defines an automorphism $\sigma\in\mathrm{Aut}(B_K)$, and $B_K$ embeds into the semidirect product $B_K\rtimes_\sigma\langle s\rangle$. Sending $b\mapsto b_0$ and $s\mapsto s$ defines a homomorphism $\Gamma_K\to B_K\rtimes_\sigma\langle s\rangle$ carrying $g_i$ to $\lbrack b_0,b_i\rbrack$. When $i\ge 1$ satisfies $i-1\notin K$, no defining relation of $B_K$ links $b_0$ and $b_i$ (as $|i-0|=i$), so killing $b_j\mapsto 1$ for every $j\notin\{0,i\}$ maps $B_K$ onto the nonabelian free group $F(b_0,b_i)$, in which $\lbrack b_0,b_i\rbrack\ne 1$. Thus $g_i=1$ in $\Gamma_K$ if and only if $i-1\in K$.

Because the set of defining relators of $\Gamma_K$ in~\eqref{eq:gamma-k} is computably enumerable, Higman's embedding theorem~\cite{Higman1961} embeds $\Gamma_K$ injectively into a single fixed finitely presented group $Q$. Fix $Q$ and words representing the images of $b$ and $s$ in $Q$ once and for all (no uniform effective extraction of Higman embeddings from varying presentations is needed). Applying Hypothesis~\ref{hyp:ES} to $Q$ and the word $w_k:=g_{k+1}$ ($k\in\N$) produces a total computable sequence $k\mapsto S(k)$ of locally flat PL two-spheres in subdivisions of $\partial\Delta^5\cong S^4$ with the following properties.
\begin{itemize}
\item if $k\in K$, then $w_k=1$ in $Q$, so $S(k)$ bounds a PL embedded three-ball in $S^4$ (and $\pi_1(S^4\setminus S(k))\cong\Z$),
\item if $k\notin K$, then $w_k\ne 1$ in $Q$, so $\pi_1(S^4\setminus S(k))\not\cong\Z$.
\end{itemize}
From the finite simplicial pair $(L_k,S(k))$ output by Hypothesis~\ref{hyp:ES} ($L_k$ a subdivision of $\partial\Delta^5$ and $S(k)\subset L_k$ a subcomplex), an explicit finite presentation of $\pi_1(S^4\setminus S(k))$ can be computed effectively: pass to the first barycentric subdivision $L_k'$ (the order complex of faces of $L_k$), where $S(k)'$ is a full subcomplex, and take the induced subcomplex $M_k\subset L_k'$ spanned by all vertices of $L_k'\setminus S(k)'$. Linearly deleting the $S(k)'$-barycentric coordinates and renormalizing exhibits $M_k$ as a strong deformation retract of $|L_k'|\setminus |S(k)'|=S^4\setminus S(k)$, from whose $2$-skeleton and a chosen maximal spanning tree one reads off a finite group presentation $\mathcal{P}_k$ of $\pi_1(S^4\setminus S(k))$.

\begin{lemma}[Kleene self-referential finite-quotient filter]\label{lem:kleene-filter}
Assume Hypothesis~\ref{hyp:ES}. There exists a total computable function $(e,n)\mapsto k(e,n)\in\N$ such that, for every $(e,n)\in\N^2$:
\begin{enumerate}
\item $k(e,n)\in K$ if and only if $n\in W_e$. And
\item \emph{every} finite quotient of $\pi_1\bigl(S^4\setminus S(k(e,n))\bigr)$ is cyclic.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $B(k)$ be the predicate asserting that the computed finite presentation $\mathcal{P}_k$ of $\pi_1(S^4\setminus S(k))$ admits a homomorphism into some finite symmetric group $S_m$ ($m\ge 3$) whose image on the generators of $\mathcal{P}_k$ has at least one noncommuting pair. Because $\mathcal{P}_k$ is computed effectively from $k$ and one can dovetail over $m\ge 3$ and all generator assignments in $S_m^d$ testing the finite list of relators of $\mathcal{P}_k$ and pairwise commutativity, the set $\{k\in\N : B(k)\}$ is computably enumerable. Crucially, whenever $k\in K$, $S(k)$ is PL unknotted, so $\pi_1(S^4\setminus S(k))\cong\Z$ is abelian and $B(k)$ is false.

By the $s$-$m$-$n$ specialization theorem and Kleene's recursion theorem with parameters~\cite{Kleene1952}, construct a total computable index function $k(e,n)$ by explicit self-reference. Let $d(x,e,n)$ be a total computable function specializing a four-argument program $x$ at its first three arguments $(x,e,n)$ to a one-input program, and let $c$ be the index of a four-argument program $\Phi_c(x,e,n,y)$ which ignores $y$ and runs in parallel (dovetailing steps) a simulation verifying $n\in W_e$ and an enumeration searching for a witness to $B\bigl(d(x,e,n)\bigr)$, halting as soon as \emph{either} branch succeeds. Set $k(e,n):=d(c,e,n)$. Computing the integer $k(e,n)$ performs purely syntactic index substitution without running either search. By definition of $c$ and $K=\{k : 0\in W_k\}$,
\[
  k(e,n)\in K \quad\Longleftrightarrow\quad \bigl(n\in W_e \;\text{ or }\; B(k(e,n))\bigr).
\]
If $B(k(e,n))$ held for some $(e,n)$, the right-hand disjunction would hold, forcing $k(e,n)\in K$, yet $k\in K$ implies $\neg B(k)$, a contradiction. Hence $B(k(e,n))$ is false for \emph{every} $(e,n)\in\N^2$. Consequently, $k(e,n)\in K\iff n\in W_e$, and by Cayley's theorem every finite quotient of $G_{e,n}=\pi_1\bigl(S^4\setminus S(k(e,n))\bigr)$ is abelian, hence a quotient of $G_{e,n}^{\mathrm{ab}}\cong\Z$ and therefore cyclic.
\end{proof}

Notice that Lemma~\ref{lem:kleene-filter} relies on the positive implication ($k\in K\implies S(k)$ unknotted) and performs no test on negative words. The same self-referential mechanism suppresses any uniformly computably enumerable bad event that is impossible on unknotted spheres. Our next purely algebraic lemma translates cyclic finite quotients into perfection of the derived subgroup.

\begin{lemma}[Cyclic finite quotients imply $G'=G''$]\label{lem:cyclic-implies-perfect}
Let $G$ be a finitely generated group with $G^{\mathrm{ab}}\cong\Z$ such that every finite quotient of $G$ is cyclic. Then $G'=G''$.
\end{lemma}
\begin{proof}
Choose an element $u\in G$ mapping to a generator of $G^{\mathrm{ab}}\cong\Z$. In the metabelian quotient $G/G''\cong M\rtimes\langle u\rangle$, conjugation by $u$ makes $M=G'/G''$ a module over $\LL=\Z\lbrack t,t^{-1}\rbrack$. Because $G$ is finitely generated, say by $\{u,g_1,\dots,g_d\}$, adjusting each $g_i$ by a power of $u$ so that $y_i=g_i u^{-\epsilon(g_i)}\in G'$ gives $G=\langle u,y_1,\dots,y_d\rangle$, whence $M$ is generated as a $\LL$-module by the finite set of images of $y_i$ ($1\le i\le d$) and $\lbrack y_i,y_j\rbrack$ ($1\le i<j\le d$) (more directly, any element of $G/G''$ writes as a word in $u^{\pm 1}$ and $y_i^{\pm 1}$, and moving all powers of $u$ to the right converts the total exponent-$0$ subgroup $M$ into the $\LL$-span of $\bar{y}_1,\dots,\bar{y}_d$). The quotient by $(t-1)M$ is abelian because the action becomes trivial. Thus the derived subgroup $M$ of $G/G''$ satisfies $(t-1)M=M$.

Suppose for contradiction that $M\ne 0$. Because $M$ is a nonzero finitely generated $\LL$-module, Zorn's lemma supplies a maximal proper $\LL$-submodule $N<M$, so $F_0:=M/N$ is a simple $\LL$-module, hence $F_0\cong\LL/\mathfrak{m}$ for a maximal ideal $\mathfrak{m}\trianglelefteq\LL$. Thus $F_0$ is a field that is finitely generated as a $\Z$-algebra (generated as a ring by the images of $t$ and $t^{-1}$). No field of characteristic zero is finitely generated as a $\Z$-algebra. Indeed, if $\Q\hookrightarrow F_0$, Zariski's lemma applied over $\Q$ would make $F_0$ a finite-degree number field, whose elements generated as a ring by $\lambda,\lambda^{-1}$ have denominators divisible by only finitely many rational primes, hence cannot contain all of $\Q$. Therefore $\mathrm{char}(F_0)=p>0$ for a prime $p$, and Zariski's lemma over $\F_p$ shows that $F_0$ is a finite algebraic extension of $\F_p$, hence a \emph{finite field}. Moreover, $(t-1)M=M$ gives $(t-1)F_0=F_0\ne 0$, so the image $\lambda\in F_0^\times$ of $t$ satisfies $\lambda\ne 1$. Passing from $G/G''=M\rtimes\Z$ to the quotient $(M/N)\rtimes (\Z/\ord_{F_0^\times}(\lambda)\Z)=F_0^+\rtimes\langle\lambda\rangle$ yields a finite quotient of $G$ that is nonabelian because $\lambda\cdot 1=\lambda\ne 1$ in $F_0^+$, contradicting the hypothesis that all finite quotients of $G$ are cyclic. Hence $M=0$ and $G'=G''$.
\end{proof}

Combining Lemmas~\ref{lem:kleene-filter} and~\ref{lem:cyclic-implies-perfect}, every filtered companion group $G=G_{e,n}$ is finitely generated (in fact finitely presented via $\mathcal{P}_{k(e,n)}$) with $G^{\mathrm{ab}}\cong\Z$, only cyclic finite quotients, and $G'=G''$. For any satellite group $H=P*_{a=u} G$ and any homomorphism $\rho$ from $H$ to a finite group $F$ or to $\GL_n(k)$ over a field $k$, the image $\rho(G)$ is a finitely generated finite or linear group, hence residually finite by Mal'cev's theorem~\cite{Malcev1940,Nica2013}. Since every finite quotient of $\rho(G)$ is a finite quotient of $G$ and therefore cyclic, $\rho(G)$ is abelian, so $\rho(G')=\{1\}$. Because $\ker(q\colon H\twoheadrightarrow P)=\nc{G'}_H$ (by~\eqref{eq:ker-q-free-product}), $\rho$ kills $\ker q$ and factors through $q$---uniquely since $q\circ j=\mathrm{id}_P$ makes $q$ surjective---even when $\rho(P)$ is nonabelian. Simultaneously, $G'=G''$ implies that $\ker q$ is perfect (giving transfinite derived-quotient isomorphisms $H/H^{(\alpha)}\xrightarrow{\sim} P/P^{(\alpha)}$ as in the proof of Theorem~\ref{thm:icosahedral-family}) and, by Lemma~\ref{lem:coeff-comparison}(2), ensures homology isomorphisms in every degree for every local coefficient system pulled back from $P$.

\section{Smooth algebraic disk encodings and relative tube isotopy}\label{sec:coding}

We use the classical compatible smoothing theorem for locally flat codimension-two PL submanifolds in this dimension~\cite[pp.~5--8]{Wall1967}, with smoothing and regular-neighborhood theory~\cite[Part~II, Theorem~4.2]{HirschMazur1974} and~\cite[Chapter~3]{RourkeSanderson1972}. Thus a locally flat PL sphere in the standard PL four-sphere has a smooth realization in the standard smooth four-sphere with compatible triangulations of the pair and of a tubular neighborhood and its exterior. Self-intersection gives Euler class zero, so the PL normal disk bundle is trivial. Use its product smoothing. Smooth the exterior compatibly and insert in a PL collar a concordance of the two induced boundary smoothings. The obstructions on the exterior and the boundary cylinder relative to its ends vanish since $\mathrm{PL}/\mathrm{O}$ is $6$-connected. Glue using product collars. For the absolute uniqueness used here see~\cite[Theorem~3.5(2)]{FNOP2025}. We need existence only. The algorithm will search for finite witnesses.

\subsection{Fixed algebraic pattern coordinates}\label{subsec:disk-codes}

Identify $S^4=\{(X,Y)\in\R^3\oplus\R^2 : |X|^2+|Y|^2=1\}$, with upper closed four-ball $B^4=\{(X,Y)\in S^4 : X_3\ge 0\}$ and boundary $S^3=\{X_3=0\}$. By a \emph{closed-form rational-radical map} on a compact semialgebraic domain $\Omega$ (such as $\disk^2=\{x\in\R^2 : |x|\le 1\}$ or $S^2\times\disk^2\subset\R^3\times\R^2$), we mean a vector of finite formal expressions built from rational constants and the ambient real coordinates by addition, subtraction, multiplication, division, and principal square roots $\sqrt{\cdot}$, such that every denominator and every radicand appearing in the expression tree is strictly positive at every point of $\Omega$. Such a formula defines a $C^\infty$ map on an open neighborhood of $\Omega$. Inputs to a disk-recognition algorithm are solely closed-form rational-radical embeddings $\disk^2\hookrightarrow B^4$ with a prescribed restriction on $S^1=\partial\disk^2$, carrying no auxiliary word, triangulation, or derivation history.

Fix a rational constant $0<\delta<1$ and define the standard reference normal tube $F_0\colon S^2\times\disk^2\to S^4$ ($z=(z_1,z_2,z_3)\in S^2$, $v\in\disk^2$) by
\begin{equation}\label{eq:ref-tube}
  F_0(z,v) = \Bigl(\sqrt{1-\delta^2|v|^2}\,z,\;\delta v\Bigr).
\end{equation}
Notice that $F_0$ is a smooth embedding with core $F_0(z,0)=(z,0)$ equal to the standard two-sphere $S^2\times\{0\}\subset S^4$. Its northern half $z_3\ge 0$ maps onto the smooth pattern ball $U_0=\{(X,Y)\in B^4 : |Y|\le\delta\}$, meeting the equatorial three-sphere $S^3=\{X_3=0\}$ along the solid torus $\{X_3=0,\;|Y|\le\delta\}$, whose complementary core in $S^3$ is the circle $\eta=\{X=0,\;|Y|=1\}$.

Given any smooth ribbon disk $D\subset B^4$ with infinite-order $a\in P'$, arrange the unknotted representative $\eta\subset\operatorname{int} X_J$ to be $\{X=0\}\subset S^3$ as in Subsection~\ref{subsec:satellite}. By compactness of $D$ and $D\cap\{X=0\}=\varnothing$, choose rational $\delta\in(0,1)$ close enough to~$1$ that $D$ lies entirely inside $\{|Y|<\delta\}$. Parameterizing the northern hemisphere $S_+^2=\{z\in S^2 : z_3\ge 0\}$ by the unit disk $\disk^2$ via $z(x)=\bigl(2x/(1+|x|^2),\,(1-|x|^2)/(1+|x|^2)\bigr)$ ($x\in\disk^2$), the pattern disk corresponds to a smooth neat embedding $h=(h_1,h_2)\colon\disk^2\hookrightarrow\disk^2\times\operatorname{int}\disk^2$ satisfying $|h_1(x)|=1\iff |x|=1$ transversely. By boundary transversality,
\[
  c(x) = \frac{1-|h_1(x)|^2}{1-|x|^2}
\]
extends smoothly to a strictly positive $C^\infty$ function on $\disk^2$. Approximating $h_1,h_2,c$ uniformly in $C^1(\disk^2)$ by polynomial vectors $p,r\in\Q\lbrack x_1,x_2\rbrack^2$ and a strictly positive polynomial $d\in\Q\lbrack x_1,x_2\rbrack$ ($d>0$ on $\disk^2$, $|r|<\rho_0<1$ on $\disk^2$, $|p|>0$ near $S^1$), set
\begin{equation}\label{eq:algebraic-pattern}
  (h_{*,1},h_{*,2})(x) = \left(\frac{p(x)}{\sqrt{|p(x)|^2 + (1-|x|^2)\,d(x)}},\; r(x)\right)\qquad (x\in\disk^2),
\end{equation}
and define the closed-form rational-radical map $h_*(x)=(z(h_{*,1}(x)),h_{*,2}(x))$, giving an embedding $h_*\colon\disk^2\hookrightarrow S_+^2\times\operatorname{int}\disk^2$. Notice that $|h_{*,1}(x)|=1\iff |x|=1$ holds identically. Interpolate the input triples $(h_1,h_2,c)$ and $(p,r,d)$ in the formula before normalizing. This preserves the boundary condition and transversality. The paths consist of embeddings for sufficiently close approximations by compact $C^1$ stability. They extend ambiently within the pattern, away from its internal face. In particular the axis, peripheral paths and group identifications transport along the isotopy. The ribbon property is preserved under boundary motion as well. Extend the induced boundary isotopy radially, tapering to the identity on an inner ball. This extension preserves radii, and composing its inverse with the original ambient isotopy gives an isotopy relative to $S^3$. Apply this observation also to a ribbon presentation of the original disk.

In these coordinates fix $h_*$, $D_*:=F_0\circ h_*$ and $J_*:=D_*|_{S^1}$ before the input varies. This choice is existential for each seed. Only finitely many rational coefficients are hardwired. To obtain the arbitrarily small motion in the original coordinates claimed in Theorem~\ref{thm:conditional-recognition}, let $A$ denote the ambient change putting the axis in standard position. Postcompose \emph{all} disk formulas, including the reference, by a single rational-radical diffeomorphism close to $A^{-1}$. To construct it, approximate the coordinates of $A^{-1}$ on the hemisphere by rational polynomials, approximating its third coordinate as $X_3$ times an approximation of the smooth strictly positive quotient by $X_3$. Normalize the vector to length one. Smooth extension to a neighborhood followed by polynomial approximation with derivatives gives any specified finite order of closeness for this construction and for~\eqref{eq:algebraic-pattern}. For instance, use a cutoff extension on a box and tensor Bernstein polynomials, whose derivatives converge by the finite-difference formulas, then approximate their coefficients by rationals. Sufficiently close approximations are diffeomorphisms by $C^1$ stability and compactness, also along the normalized straight interpolation. Thus the composite moves the original parameterized disk by an arbitrarily small isotopy, which extends to a small ambient isotopy by extending the velocity in fixed local charts with cutoffs. Conjugation by the fixed diffeomorphism preserves isotopies relative to $S^3$. We work below before this final postcomposition.

\begin{lemma}[Effective algebraic normal tube and relative unknotted isotopy]\label{lem:effective-tube}
There is a partial computable procedure which, given any finite simplicial pair $(L,S_{\mathrm{PL}})$ representing a locally flat PL two-sphere $S_{\mathrm{PL}}$ in a finite subdivision $L$ of the standard PL $S^4$, halts and outputs a closed-form rational-radical tube embedding $F\colon S^2\times\disk^2\hookrightarrow S^4$ with the following properties.
\begin{enumerate}
\item the core pair has a compatible triangulation PL isomorphic to $(L,S_{\mathrm{PL}})$, and its compact exterior is PL homeomorphic in compatible triangulations to a PL exterior of $S_{\mathrm{PL}}$. Moreover $F(z,v)=F_0(z,v)$ identically on the equator $z_3=0$, and the third coordinate $X_3$ of $F(z,v)$ has the exact sign of $z_3$ ($X_3>0$ for $z_3>0$, $X_3=0$ for $z_3=0$, and $X_3<0$ for $z_3<0$), with positive transverse derivative at the equator,
\item on the southern hemisphere $S_-^2=\{z_3\le 0\}$, the southern core disk $F(S_-^2\times\{0\})\subset\{X_3\le 0\}$ is smoothly isotopic to the standard southern cap $F_0(S_-^2\times\{0\})$ inside $\{X_3\le 0\}$ relative to the entire boundary $\{X_3=0\}$,
\item if $S_{\mathrm{PL}}$ bounds a PL embedded three-ball in $S^4$, then the smooth disk $F\circ h_*\colon\disk^2\hookrightarrow B^4$ is smoothly ambient isotopic in $B^4$ \emph{relative to} $S^3=\partial B^4$ to the fixed reference disk $D_*=F_0\circ h_*$.
\end{enumerate}
\end{lemma}
\begin{proof}
Consider candidate tubes of the form
\begin{equation}\label{eq:candidate-tube}
  F_p(z,v) = \frac{F_0(z,v) + z_3\,p(z,v)}{\bigl|F_0(z,v) + z_3\,p(z,v)\bigr|},
  \qquad p\in\Q\lbrack z_1,z_2,z_3,v_1,v_2\rbrack^5.
\end{equation}
On $z_3=0$, $F_p(z,v)=F_0(z,v)$ holds automatically because $|F_0(z,v)|=1$. For a given rational polynomial five-vector $p$, we test via Tarski--Seidenberg quantifier elimination over the real closed field $\R$~\cite[Chapters~1--2]{BochnakCosteRoy1998} the following requirements hold.
\begin{itemize}
\item $|F_0(z,v)+z_3\lambda p(z,v)|^2>0$ for all $(z,v)\in S^2\times\disk^2$ and $\lambda=1$ (and for all $0\le\lambda\le 1$ when $z_3\le 0$),
\item the third coordinate of $F_p(z,v)$ satisfies $X_3 z_3>0$ for all $z_3\ne 0$ (and $\partial X_3/\partial z_3>0$ along $z_3=0$), and the same holds for $F_{\lambda p}$ on $z_3\le 0$ for all $0\le\lambda\le 1$,
\item $F_p\colon S^2\times\disk^2\to S^4$ is injective with injective differential on the tangent space at every point of $S^2\times\disk^2$, and $F_{\lambda p}|_{S_-^2\times\disk^2}$ is an embedding into $\{X_3\le 0\}$ for every $0\le\lambda\le 1$.
\end{itemize}
All three conditions are first-order sentences reducible to polynomial conditions over $\Q$, hence decidable, using auxiliary variables for the positive radicals and clearing positive denominators. Every passing $F_p$ satisfies the equatorial, sign, and southern-isotopy requirements of~(1) and~(2) via $\lambda\in\lbrack 0,1\rbrack$.

\smallskip\noindent\emph{Existence of an algebraic candidate matching $S_{\mathrm{PL}}$.}
Start with a compatible smooth realization $\Sigma$. In a smooth chart straighten a small patch onto the standard sphere around the south pole, using a cutoff isotopy. Stereographic projection from that pole now gives a plane outside a compact set. Contract toward the origin in these coordinates to put the entire exceptional set strictly inside the northern hemisphere. Hence for some $\varepsilon_0>0$, the sphere agrees with the standard sphere in $\{X_3\le\varepsilon_0\}$. Parametrize it by $S^2$ using the standard parametrization on a slightly smaller southern region (a circle diffeomorphism extends over a disk). Its oriented normal bundle is trivial by self-intersection, and the standard framing on the southern disk extends, since that disk is contractible. Choose a narrow tube agreeing with the standard tube of radius $\delta_0<\delta$ there. Away from that region compactness permits $\delta_0$ small enough to keep the whole northern remainder strictly north. Apply an ambient radial diffeomorphism increasing $|Y|$ from $[0,\delta_0]$ linearly onto $[0,\delta]$, interpolating monotonically to the identity near $1$ and adjusting $|X|$ while preserving its direction. This gives a tube $\widetilde F$ with the required signs, identical to $F_0$ for $z_3\le\varepsilon_1$ for some $\varepsilon_1>0$. Write $\widetilde F-F_0=z_3g$, with smooth $g$ zero there. As above approximate an extension of $g$ in $C^1$ by rational polynomials. Then $F_p$ is arbitrarily close to $\widetilde F$ in $C^1$. The transverse derivative and compactness preserve the signs, and $F_{\lambda p}$ on the southern half is uniformly close to $F_0$. Normalized interpolation from $\widetilde F$ to $F_p$ gives an isotopy of embeddings. On the core and the subtube of radius $1/2$ it extends ambiently, so the compatible pair and exterior types are retained.

\smallskip\noindent\emph{Effective verification of the PL pair type via division-free affine face correction.}
Search simultaneously over passing $p$ and two finite witnesses. First enumerate finite simplicial pairs $(K,K_0)$ with semialgebraic simplex formulas over real algebraic numbers defining a compatible triangulation of $(S^4,F_p(S^2\times\{0\}))$. Require agreement on common faces, full simplex rank on closed simplices with $C^1$ extensions to open affine neighborhoods, global bijectivity, and equality of the indicated subcomplex image with the core. Enumerate extensions along with the maps. All tests, including existence and continuity of derivatives by the limit criterion, are first-order over real closed fields. Require isomorphic rectilinear subdivisions of this pair and $(L,S_{\mathrm{PL}})$. Second, make the same triangulation and subdivision tests for the smooth exterior
\[
 W_p=S^4\setminus F_p\bigl(S^2\times\operatorname{int}\disk^2_{1/2}\bigr)
\]
with its boundary, comparing to the complement of an open derived regular neighborhood of $S_{\mathrm{PL}}$ and its boundary. This additional check lets us use the exterior directly. In both searches the unknown subdivision vertex coordinates can be real variables. For each finite incidence list, the required affine independence, carrier, intersection and covering conditions are first-order, as is the correspondence of the subcomplexes. Thus no rationality assumption on subdivision vertices is needed.

A match certifies the stated PL types in compatible triangulations by the definition of a smooth ($C^1$) triangulation and Whitehead's triangulation theorem~\cite[Chapter~II]{Munkres1966}. In a ball or half-ball chart the inverse is locally Lipschitz by full rank on closed pieces and the finite cover argument below applied to segments. Thus distinct tangent rays cannot acquire equal derivatives, even across simplices. There is no requirement of ambient PL isotopy. For the candidate constructed above, compatibility and regular-neighborhood uniqueness give the exterior PL type. The compact exterior is a Nash manifold with boundary, since the tube is analytic semialgebraic with nonsingular differential. A compatible Nash triangulation exists by~\cite[Definitions~6.1--6.3 and Proposition~6.18]{Shiota1984}. Its finite semialgebraic formulas may have real coefficients. Existentially quantifying these coefficients in the finite tests and using real closed field transfer gives algebraic coefficients as well. We next construct the closed-pair witness. Dovetail the finite tests, so no failed candidate can delay a successful one indefinitely.

To prove that this search always terminates on a suitable $F_p$, transport a compatible smooth triangulation of the realized pair through the ambient isotopy to get $\varphi\colon (|K|,|K_0|)\to\bigl(S^4,F_p(S^2\times\{0\})\bigr)$~\cite{Munkres1966} and pass to one barycentric subdivision so that $K_0$ is a \emph{full} subcomplex of $K$ (every simplex $\sigma$ of $K$ meets $K_0$ in a single possibly empty face $I_\sigma=\sigma\cap K_0$). Approximate each ambient simplex map $\varphi_\sigma$ by vector-valued Bernstein polynomials of degree $N$ with rational sample values rounded consistently on shared vertices/grid points to error $o(1/N)$. Because first derivatives of degree-$N$ Bernstein polynomials are $N$ times first differences of adjacent sample values, this yields a continuous piecewise-polynomial map $\varphi^{(0)}\colon |K|\to\R^5$ converging uniformly in $C^1$ on every closed simplex as $N\to\infty$. Separately, apply the same rational-Bernstein $C^1$ approximation in the three ambient coordinates of $S^2$ to $F_p(\cdot,0)^{-1}\circ\varphi|_{|K_0|}\colon |K_0|\to S^2$, radially normalize to $S^2$, and postcompose with $F_p(\cdot,0)$ to obtain a piecewise-semialgebraic $C^1$-close map $\theta\colon |K_0|\to F_p(S^2\times\{0\})$.

Now, on each simplex $\sigma$ of $K$ with vertex set $V_\sigma$ and nonempty core intersection $I=I_\sigma=\sigma\cap K_0\ne\varnothing$, let $h_\sigma=(\theta-\varphi^{(0)})|_{\Delta_I}\colon\Delta_I\to\R^5$ be the $C^1$-small discrepancy on the face $\Delta_I$ (extended smoothly and semialgebraically to an open neighborhood of $\Delta_I$ in its affine plane $H_I=\{y\in\R^{V_\sigma} : y_k=0\ (k\notin I),\;\sum_{j\in I} y_j=1\}$). For barycentric coordinates $x=(x_k)_{k\in V_\sigma}$, write $\pi_I(x)$ for the restriction retaining coordinates in $I$ (and $0$ outside $I$) and $s_I(x)=\sum_{j\in I} x_j$, and define the division-free affine extension
\begin{equation}\label{eq:face-extension}
  (E_I h_\sigma)(x) \;=\; \sum_{i\in I} x_i\, h_\sigma\!\Bigl(\pi_I(x) + \bigl(1-s_I(x)\bigr)e_i\Bigr),
\end{equation}
setting $E_\varnothing h_\sigma\equiv 0$ when $I_\sigma=\varnothing$. Four properties follow from~\eqref{eq:face-extension}.
\begin{itemize}
\item For every $x\in\Delta_\sigma$ ($x_k\ge 0$, $\sum_{k\in V_\sigma} x_k=1$), we have $0\le s_I(x)\le 1$, so each argument $y^{(i)}(x)=\pi_I(x)+(1-s_I(x))e_i$ has nonnegative coordinates supported on $I$ summing to $s_I(x)+(1-s_I(x))=1$, hence lies \emph{inside the closed face $\Delta_I$ itself}, and~\eqref{eq:face-extension} is smooth semialgebraic on an open affine neighborhood of $\Delta_\sigma$ with no division at $s_I=0$.
\item On $\Delta_I$ ($s_I(x)=1$, $\pi_I(x)=x$), every $y^{(i)}(x)=x$ and $(E_I h_\sigma)(x)=\bigl(\sum_{i\in I} x_i\bigr)h_\sigma(x)=h_\sigma(x)$.
\item Across any common face $\tau=\sigma_1\cap\sigma_2$, fullness of $K_0$ gives $I_{\sigma_1}\cap\tau=\tau\cap K_0=I_{\sigma_2}\cap\tau=:J$. For every $x\in\Delta_\tau$, we have $x_i=0$ for $i\in (I_{\sigma_1}\cup I_{\sigma_2})\setminus J$, $\pi_{I_{\sigma_1}}(x)=\pi_J(x)=\pi_{I_{\sigma_2}}(x)$, and $s_{I_{\sigma_1}}(x)=s_J(x)=s_{I_{\sigma_2}}(x)$, so $(E_{I_{\sigma_1}} h_{\sigma_1})|_{\Delta_\tau}$ and $(E_{I_{\sigma_2}} h_{\sigma_2})|_{\Delta_\tau}$ both collapse identically to $E_J(h|_{\Delta_J})$ (zero if $J=\varnothing$).
\item Each affine substitution $x\mapsto y^{(i)}(x)$ has constant derivative bounded solely in terms of $\dim\sigma\le 4$, so $\|E_I h_\sigma\|_{C^1(\Delta_\sigma)}\le C_4\|h_\sigma\|_{C^1(\Delta_I)}$.
\end{itemize}
Setting $\psi(x)=\bigl(\varphi^{(0)}(x)+(E_{I_\sigma} h_\sigma)(x)\bigr)/\bigl|\varphi^{(0)}(x)+(E_{I_\sigma} h_\sigma)(x)\bigr|$ maps $|K_0|$ via $\theta$ onto $F_p(S^2\times\{0\})$ and approximates $\varphi$ arbitrarily closely in $C^1$ on every closed simplex, preserving full closed-simplex rank. To check global injectivity, on each closed top-simplex image under $\varphi$ the inverse to the parametrization is Lipschitz for ambient chord distance. This follows locally by full rank and smooth extension, then globally by compactness and injectivity. Thus $\psi\circ\varphi^{-1}-\mathrm{id}$ has arbitrarily small Lipschitz constant there, measured in $\R^5$. Join points of $S^4$ by a minimizing great-circle segment. Step to the last parameter in any of the finitely many closed pieces containing the current point, choosing the farthest such endpoint. Until the end, at least one piece contains the current point and points immediately to its right in a sequence, by finiteness and closedness. Each step exhausts one piece. The sum of the chord lengths is bounded by the arc length, at most $\pi/2$ times the original chord. The difference map therefore has global Lipschitz constant less than one for sufficiently close approximation. This gives injectivity of $\psi$ and hence of $\theta$. Compactness and invariance of domain give surjectivity on both spheres. This finishes the proof of termination.

\smallskip\noindent\emph{Proof of~(3) (explicit relative tube isotopy on unknotted inputs).}
If $S_{\mathrm{PL}}$ bounds a PL three-ball, it has the standard PL exterior. Indeed a PL ball in this dimension is locally flat, by the three-dimensional PL Schoenflies theorem on links (at a boundary vertex the link disk in $S^3$ is standard). Use a collar and a transverse interval neighborhood to shrink its boundary into a small chart inside the ball, by a PL ambient isotopy. Equivalently, extend the ball a little past its boundary and use concentric PL balls in the extended three-ball, extending the radial isotopy over a normal interval by a PL collar. The compact exterior of the smooth core $\Sigma_F$ is consequently diffeomorphic to $S^1\times B^3$ by the exterior certificate and~\cite[Theorem~3.5(2)]{FNOP2025}. The gluing discrepancy on $S^1\times S^2$ extends over $S^1\times B^3$ by Laudenbach--Po\'enaru~\cite[pp.~337--344]{LaudenbachPoenaru1972}. Glue the identification of the tubes to the adjusted exterior diffeomorphism, using collars. Thus $(S^4,\Sigma_F)$ is diffeomorphic as a pair to the standard pair, and $\Sigma_F$ bounds a smooth three-ball $W^3$.

We need a conclusion relative to the entire equator. By~(2) the southern ball with its core disk has standard smooth ball-pair coordinates, agreeing with the prescribed identification on the boundary. In these coordinates contract the southern ball to a tiny concentric ball by the inward radial flow. This is the restriction of an ambient isotopy preserving $\Sigma_F$ setwise. Indeed extend the generating field across the equator tangent to $\Sigma_F$, using simultaneous product charts for the transverse intersection and a partition of unity. The field components normal to $\Sigma_F$ vanish along it, so one can extend their coefficients after factoring out the normal coordinates. Near the center, a boundary point of $W^3$, the latter is a smooth half-space up to a chart change. More explicitly, after rescaling, its local parametrization converges in $C^1$ to its injective derivative on a half-ball. The squared radius on $W^3$ has positive derivative along each sufficiently short outgoing ray in these coordinates. Hence a sufficiently small round ball cuts off a boundary half-ball with a spanning disk on the small sphere. Removing this half-ball leaves a three-ball with corners. Pulling it back by the contracting flow exhibits the original northern core disk as boundary parallel, cobounding a three-ball with a spanning disk for $U$ in $S^3$.

Push through this three-ball to a parallel copy of the spanning disk just inside the boundary, fixing its boundary circle. In a half-ball model this is the isotopy of hemispherical caps toward the flat face, stopping at a shallow positive height and keeping the attaching circle fixed. Unknot spanning disks in $S^3$ are unique up to isotopy fixing $U$ by three-dimensional disk uniqueness. Push such an isotopy just inside the collar using a small positive interior height vanishing simply along the boundary. The standard northern disk is boundary parallel as well. These isotopies of neat disks extend ambiently relative to $S^3$. In local neat charts their velocity vanishes along the boundary and can be extended with this constraint by factoring out the boundary defining function. After aligning the disk as a set, the two parameterizations differ by a disk diffeomorphism fixed on the circle. By collar uniqueness isotope it relative to the circle to fix a collar. In plane coordinates on the interior, enclose its support strictly inside a square. Smale~\cite[Theorem~B, p.~621]{Smale1959} gives a path to the identity fixing a neighborhood of the square boundary at each time. Interpolate finitely many $C^1$-close successive samples with smooth time cutoffs to obtain a smooth isotopy fixed on a common collar. Isotopy extension aligns the parameterizations pointwise. The resulting northern tube, still called $F$, equals $F_0$ on the zero section and on the equatorial face.

It remains to isotope the parameterized northern tube $F|_{S_+^2\times\disk^2}$ onto $F_0|_{S_+^2\times\disk^2}$ on a subtube containing $\im(h_*)$ in $B^4$ relative to $S^3$. Fix $\rho_*\in\bigl(\max_{\disk^2}|h_{*,2}|,1\bigr)$, so $\im(h_*)\subset S_+^2\times\disk_{\rho_*}^2$. Extend $F_0$ slightly to $S_+^2\times\disk_{\delta'/\delta}^2\hookrightarrow B^4$ ($\delta<\delta'<1$), and choose a radial diffeomorphism $\phi\colon\operatorname{int}\disk_{\delta'/\delta}^2\xrightarrow{\sim}\R^2$ equal to the identity on $\disk_1^2$, giving a smooth normal chart $\widetilde{F}_0=F_0\circ(\mathrm{id}\times\phi^{-1})\colon S_+^2\times\R^2\hookrightarrow B^4$. On a collar of the equator the whole fiber image is in this chart by compactness and equality on the face. Away from that collar shrink the parameter by $v\mapsto c(z)v$ with $0<c\le1$, choosing $c=1$ near the equator and small enough elsewhere to place the whole tube in the chart. Interpolation from $1$ to $c$ is an isotopy of tube embeddings fixed on the equatorial face. Consider the coordinate representation $\widehat{F}=\widetilde{F}_0^{-1}\circ F\colon S_+^2\times\disk_1^2\hookrightarrow S_+^2\times\R^2$. Since $\widehat{F}(z,0)=(z,0)$ for all $z\in S_+^2$ and $\widehat{F}(z,v)=(z,v)$ for $z_3=0$ and $|v|\le 1$, the vertical fiber differential along the zero section,
\[
  A(z) := \mathrm{pr}_2\circ D_v\widehat{F}(z,0) \in \GL_2^+(\R)\qquad (z\in S_+^2),
\]
is invertible by the block triangular differential along the fixed core. It is the identity on the equator and hence has positive determinant everywhere. Polar decomposition and lifting the rotation to an angle zero on the boundary give a smooth homotopy $A_s$ from the constant identity to $A^{-1}$ relative to the boundary. Apply the ambient flow of the vertical field
\[
 (z,w)\longmapsto (0,\chi(|w|)\,(\partial_s A_s(z))A_s(z)^{-1}w),
\]
where $\chi$ is smooth, compactly supported and one near zero. This field vanishes on the equatorial face and extends by zero outside the chart. Its flow keeps the chart invariant. On the corrected embedding $\widehat F=(U,V)$ we now have $D_v V(z,0)=I_2$. The horizontal derivative $D_v U(z,0)$ may still be nonzero.

For $t>0$ precompose with fiber contraction by $t$ and postcompose with expansion by $1/t$. Since $V(z,0)=0$, we have
\[
 \widehat F_t(z,v)=\big(U(z,tv),t^{-1}V(z,tv)\big)
 =\left(U(z,tv),\int_0^1 D_v V(z,stv)\,v\,ds\right).
\]
This extends smoothly to $(z,v)$ at $t=0$, regardless of the horizontal derivative. Every stage is an embedding on $S_+^2\times\disk^2_{\rho_*}$ fixed on the equatorial face. Composing with $h_*$ and $\widetilde F_0$ gives a smooth isotopy of neat disk embeddings with pointwise fixed boundary, from $D_*$ to the adjusted satellite. The shrinkage and frame corrections also give such isotopies on the pattern. Ambient extension relative to $S^3$ as above proves~(3), without any connectedness assumption on $\mathrm{Diff}(B^4,\partial B^4)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:conditional-recognition} and Corollary~\ref{cor:undecidable-predicates}]
Given $(e,n)\in\N^2$, compute $k=k(e,n)$ via Lemma~\ref{lem:kleene-filter}, invoke Hypothesis~\ref{hyp:ES} on $(Q,g_{k+1})$ to obtain the PL two-sphere pair $\bigl(L_{k},S(k)\bigr)$, run Lemma~\ref{lem:effective-tube} to obtain the closed-form rational-radical tube $F_{e,n}\colon S^2\times\disk^2\hookrightarrow S^4$, and output the closed-form rational-radical disk formula $D_{e,n}:=F_{e,n}\circ h_*\colon\disk^2\hookrightarrow B^4$. Because $h_*(S^1)\subset \{z_3=0\}\times\operatorname{int}\disk^2$ and $F_{e,n}=F_0$ on $z_3=0$, every output restricts on $S^1$ to the exact same boundary parameterization $F_0\circ h_*|_{S^1}=J_*$, and $X_3(D_{e,n}(x))>0$ for all $|x|<1$ by Lemma~\ref{lem:effective-tube}(1).

If $n\in W_e$, then $k(e,n)\in K$, so $S(k)$ bounds a PL embedded three-ball in $S^4$, and Lemma~\ref{lem:effective-tube}(3) proves that $D_{e,n}$ is smoothly ambient isotopic to $D_*$ in $B^4$ relative to $S^3$, establishing~(1).

For every $(e,n)$, Lemma~\ref{lem:effective-tube}(2) shows that deleting the southern hemisphere $\{X_3<0\}$ punctures the smooth core sphere $F_{e,n}(S^2\times\{0\})$ in a standard southern cap, so its northern companion exterior $Y_{e,n}$ has fundamental group $G_{e,n}\cong\pi_1\bigl(S^4\setminus S(k(e,n))\bigr)$ by Seifert--van Kampen and the complement identification of Lemma~\ref{lem:effective-tube}(1). Hence $D_{e,n}$ realizes the zero-framed satellite $D_*(a,\eta;S_{\mathrm{sm}})$ of Subsection~\ref{subsec:satellite} with companion group $G_{e,n}$. If $n\notin W_e$, then $k(e,n)\notin K$, so $G_{e,n}$ is noncyclic by Hypothesis~\ref{hyp:ES}(2), and Theorem~\ref{thm:recovery-main}(3) establishes~(2). Finally, Lemma~\ref{lem:kleene-filter}(2), Lemma~\ref{lem:cyclic-implies-perfect}, and the paragraph following Lemma~\ref{lem:cyclic-implies-perfect} establish all assertions of~(3).

Corollary~\ref{cor:undecidable-predicates} follows immediately. On $(e,n)$, every listed predicate holds when $n\in W_e$ (since $D_*$ itself is ribbon, hence handle-ribbon and homotopy-ribbon, and $D_{e,n}$ is smoothly ambient isotopic rel $S^3$ to $D_*$) and fails when $n\notin W_e$ (since even topological local equivalence $\lk$ to any locally flat homotopy-ribbon disk fails by Theorem~\ref{thm:conditional-recognition}(2)). Choosing $W_{e_0}=K$ reduces the halting problem $K$ many-one to each predicate on promised inputs.
\end{proof}

\section{Ordinary disk recognition, metamathematical bounds, and knot-level scope}\label{sec:logic}

We record two complements clarifying what happens when local knotting is forbidden on the output comparison and what logical hypotheses enter proof-search diagonalization.

\begin{proposition}[Ordinary disk recognition on arbitrary ribbon boundaries including the unknot, conditional on Hypothesis~\ref{hyp:ES}]\label{prop:ordinary-unknot}
Assume Hypothesis~\ref{hyp:ES}, and let $D_0\subset B^4$ be \emph{any} smooth ribbon disk (including the standard trivial disk spanning the unknot $U\subset S^3$), and choose a single algebraic representative $D_{0,*}$ with boundary $J_{0,*}=\partial D_{0,*}$ as in the construction below, before varying the input. Without any commutator-subgroup hypothesis on $\pi_1(X_{D_0})$, there exists a total computable map $(e,n)\mapsto D_{e,n}^{\mathrm{ord}}$ to closed-form rational-radical smooth neat disks with exact boundary $J_{0,*}$ with the following properties.
\begin{enumerate}
\item if $n\in W_e$, then $D_{e,n}^{\mathrm{ord}}$ is smoothly ambient isotopic to $D_{0,*}$ in $B^4$ relative to $S^3$,
\item if $n\notin W_e$, then $D_{e,n}^{\mathrm{ord}}$ is not homotopy-ribbon (hence neither handle-ribbon nor ribbon, nor homeomorphic as a pair in $B^4$ to any locally flat homotopy-ribbon disk, even after adding a locally flat two-knot to $D_{e,n}^{\mathrm{ord}}$ alone), \emph{although} $D_{e,n}^{\mathrm{ord}}\lk D_{0,*}$ always holds modulo two-sided local knotting.
\end{enumerate}
\end{proposition}
\begin{proof}
In the pattern coordinates of Section~\ref{sec:coding}, start with the zero section in the northern ball. Near a short subarc of its boundary form its boundary connected sum with a small copy of $(B^4,D_0)$ by the standard untwisted band. Use a small boundary half-ball and a collar inside the outer solid torus, away from the internal face. The result represents $D_0$, since a standard disk is the unit for boundary connected sum. The complementary core of the solid torus is still a meridian, as witnessed by a meridional disk of the solid torus across an untouched arc. Approximate this pattern once by~\eqref{eq:algebraic-pattern} and use the same filtered tubes as in Theorem~\ref{thm:conditional-recognition}. All outputs have identical boundary values and the positive case follows from Lemma~\ref{lem:effective-tube}(3).

Here is the geometric justification for the local comparison. Undo the small pattern isotopy for this comparison, where boundary motion is allowed. In the tube of any companion we see its northern core disk $C$ with the boundary sum just described. This local half-ball construction can be made as small as desired by isotopy in the pattern. Its image under the tube embedding is a standard chart for the same boundary sum. The disk $C$ has unknot boundary and caps by a standard disk to the companion sphere, by Lemma~\ref{lem:effective-tube}(2). In particular it is a local knot on a standard disk. To see this, take a product boundary collar of the neat pair. Removing this collar leaves a smaller interior ball containing the punctured sphere, with the concentric unknot annulus outside it. Replacing the inside by a standard disk gives the standard pair. Choose the boundary sum in the outside collar so the interior ball survives untouched. This exhibits the output, up to pair equivalence, as $D_{0,*}$ with a local sphere. This argument uses the chosen geometric pattern, independently of the group formula.

When $n\notin W_e$, Lemma~\ref{lem:meridional-split} gives $H=\pi_1(X_{D_{e,n}^{\mathrm{ord}}})\cong P*_{\langle m\rangle} G_{e,n}\cong (P'*G_{e,n}')\rtimes\langle m\rangle$ with boundary image $P$. Since $G_{e,n}$ is noncyclic with cyclic abelianization, $P\subsetneq H$, so $i_{D_{e,n}^{\mathrm{ord}}}$ is not surjective (and remains nonsurjective after further local sums on $D_{e,n}^{\mathrm{ord}}$ alone because $H\hookrightarrow H*_{\langle m\rangle} L$ is injective).
\end{proof}

\begin{proposition}[Promise semidecision and conditional proof-search diagonalization]\label{prop:promise-ce}
Assume Hypothesis~\ref{hyp:ES}, and let $(e,n)\mapsto D_{e,n}$ be the computable family of Theorem~\ref{thm:conditional-recognition} specialized at an index $e=e_{\mathrm{univ}}$ satisfying $W_{e_{\mathrm{univ}}}=K$ exactly (writing $D(k)=D_{e_{\mathrm{univ}},k}$).
\begin{enumerate}
\item On the promised outputs $\{D_{e,n} : (e,n)\in\N^2\}$, a single effective procedure halts on all and only the positive instances~$(+)$ by computing a semialgebraic triangulation of $(B^4,D_{e,n})$ marking $(S^3,J_*)$~\cite[Chapter~9]{BochnakCosteRoy1998}, extracting a finite presentation of $\pi_1(B^4\setminus D_{e,n})$ together with the images of a finite generating set of $\pi_1(S^3\setminus J_*)$, and enumerating formal relator derivations witnessing surjectivity of $i_{D_{e,n}}$. Consequently, for any decidable finite certificate format that is sound and complete on $\{D_{e,n}\}$ for any of the predicates in Corollary~\ref{cor:undecidable-predicates}, no total computable function bounds the minimum positive certificate size in terms of the formula length of $D_{e,n}$.
\item Let $T$ be a consistent, effectively axiomatized classical formal theory containing elementary arithmetic, and fix a formal coding in $T$ of Turing-machine traces and of the smooth disk predicates $\mathcal{Q}_1,\dots,\mathcal{Q}_s$ of Corollary~\ref{cor:undecidable-predicates}. \emph{Assume in addition} that $T$ verifies every concrete finite trace to a halt or to entry into a designated finite repeating loop for this coding, that $T$ proves non-halting from such a loop-entry trace and that $T$ proves the formal equivalences $\mathcal{Q}_j(\underline{D}(\underline{k}))\leftrightarrow\mathrm{Halts}(\underline{k})$ ($1\le j\le s$) for every numeral $k$, with $\mathrm{Halts}(k)$ coding program $k$ on input zero, and with the actual output code of $D(k)$ represented effectively in each instance. Then there exists an index $k_T\in\N$ such that $D(k_T)$ satisfies~$(-)$ in~\eqref{eq:promise} in the standard model, while for every $1\le j\le s$ neither $\mathcal{Q}_j(\underline{D}(\underline{k_T}))$ nor $\neg\mathcal{Q}_j(\underline{D}(\underline{k_T}))$ is provable in $T$.
\end{enumerate}
\end{proposition}
\begin{proof}
For~(1), existence of a semialgebraic triangulation of the compact semialgebraic pair $(B^4,D_{e,n})$ respecting $(S^3,J_*)$~\cite[Theorem~9.2.1]{BochnakCosteRoy1998} allows an effective search over semialgebraic simplex formulas checked by real-closed-field quantifier elimination. One may quantify any auxiliary real coefficients since the input formulas are rational-radical. From the resulting barycentric complement subcomplex (as in Section~\ref{sec:filter}), boundary surjectivity is equivalent to the finitely many exterior generators lying in the subgroup generated by boundary images modulo the exterior relators, which is computably enumerable and separates~$(+)$ (where $i_{D_*}$ is surjective) from~$(-)$ (where $i_{D_{e,n}}$ is not surjective). If a total computable function bounded the shortest valid positive certificate in terms of $|D_{e,n}|$, bounded certificate search would decide $\{n : n\in W_{e_{\mathrm{univ}}}\}$, a contradiction. (We emphasize that~(1) makes no recursive-enumerability assertion for topological local equivalence $\lk$ on arbitrary unpromised inputs.)

For~(2), fix a concrete machine numbering with specialization by prefixing finite code, so a designated transition to an absorbing state remains such a transition after specialization. Use the explicit self-substitution of Lemma~\ref{lem:kleene-filter}. A template with index $c$ and first input $x$ computes the code $k$ of $x$ with its first argument fixed to $x$, computes $D(k)$, and enumerates the $T$-proofs in order. Specialize to $x=c$ to get $k_T$. The machine ignores the remaining input. Give it the following two branches. Upon finding a proof of a positive sentence it enters a literal designated repeating loop. Upon finding a proof of a negation it halts. Take the first matching proof, using a fixed order for ties. If $k_T$ found a positive $T$-proof at step $N$, $T$ would verify the $N$-step trace into the absorbing loop, prove $\neg\mathrm{Halts}(\underline{k_T})$ by the loop-divergence hypothesis, and hence prove $\neg\mathcal{Q}_j(\underline{D}(\underline{k_T}))$ by the coded-reduction hypothesis, contradicting consistency of $T$. If $k_T$ found a negative $T$-proof at step $N$, $T$ would verify the $N$-step halting trace, prove $\mathrm{Halts}(\underline{k_T})$, and hence prove $\mathcal{Q}_j(\underline{D}(\underline{k_T}))$, again contradicting consistency of $T$. Thus neither branch ever triggers. All $\mathcal{Q}_j(\underline{D}(\underline{k_T}))$ are undecided in $T$, and $k_T$ never halts externally, so $D(k_T)$ satisfies~$(-)$.
\end{proof}

Note that in Proposition~\ref{prop:promise-ce}(2), mere consistency of $T$ applied to a naive contradiction-search machine would not exclude $T$ proving a false halting sentence (unless $\Sigma_1$-soundness is assumed), whereas the Rosser-style two-branch machine requires verification of finite halting traces, designated loop divergence and the coded topological reduction. We have neither constructed a formalization in $\mathrm{ZFC}$ proving Hypothesis~\ref{hyp:ES} and Theorem~\ref{thm:conditional-recognition} nor computed an explicit individual disk formula $D(k_{\mathrm{ZFC}})$, and therefore make no claim of an exhibited $\mathrm{ZFC}$-independent slice disk.

\begin{remark}[Distinction between supplied-disk statements and classical knot-level problems]\label{rem:knot-vs-disk}
The following distinctions delimit the conclusions.
\begin{enumerate}
\item The fixed Alexander-one examples and the conditional recognition examples start with ribbon disks. In Theorem~\ref{thm:icosahedral-family}(1) a general seed is only assumed homotopy-ribbon, and there is no claim here that its boundary is ribbon. Failure of the boundary map for the constructed disk gives no obstruction to a different disk being ribbon. These results leave the smooth Slice--Ribbon Conjecture open.
\item Theorem~\ref{thm:prime-family} exhibits \emph{one} nontrivial $\Delta_J=1$ smooth ribbon knot whose ribbon disk exterior has Baumslag group $P$. It makes no assertion that every nontrivial $\Delta_J=1$ ribbon knot bounds a ribbon disk whose group has an infinite-order element in its commutator subgroup.
\item None of our recognition statements applies to a classical knot diagram supplied without a slice disk, to a two-sphere promised to have complement group $\Z$, to welded Gauss diagrams, or to closed ribbon tori in $S^4$, and neither the ordinary nor the stable Andrews--Curtis conjecture is affected.
\end{enumerate}
\end{remark}

\section{Verification and reproducibility}\label{sec:checks}

All mathematical theorems in this paper rest on the written proofs in Sections~\ref{sec:recovery}--\ref{sec:logic}. As a finite check on the finite algebraic manipulations, group presentations, representation counts, and barycentric interpolation identities appearing in the paper, a standalone Python~\texttt{3.12.3} script (using only the Python standard library, including \texttt{fractions.Fraction} for exact rational arithmetic, with runtime assertions enabled) verified the following controls offline.
\begin{enumerate}
\item \emph{Two-band star Tietze isomorphism and Fox derivatives.} Exact free-group verification in $F(a,t)$ that substituting $(t,y,z)=(t,ata^{-1},a^2 ta^{-2})$ into $w a^{-1}$ ($w=ty^{-1}zy^{-1}$) reduces freely to the Baumslag relator $(tat^{-1})a(tat^{-1})^{-1}a^{-2}$, rejection of the mutated band word replacing $z$ by $ata^{-1}$, specializations of the original relator at $t=1$ and $a=1$, and computation of the evaluated Fox Jacobian row $(\partial r/\partial a,\partial r/\partial t)\big|_{(1,t)}=(-1,0)\in\LL^2$ (confirming that the exponent-$3$ mutation $(tat^{-1})a(tat^{-1})^{-1}a^{-3}$ yields $(-2,0)$ and loses unit Alexander determinant).
\item \emph{Finite symmetric and dihedral representation controls.} Exhaustive enumeration of homomorphisms from both presentations~\eqref{eq:baumslag-group} and~\eqref{eq:star-presentation} of $P$ into $S_3$ ($6$ marked homomorphisms) and $S_4$ ($24$ marked homomorphisms), confirming identical restriction pairs and $\rho(a)=1$ on every map, dihedral extension checks into $D_{2p}$ across four marked algebraic comparison models (the braid presentation of Remark~\ref{rem:extension-counterexample} and $\mathrm{BS}(1,2)$ into $D_6$ with $12$ maps each, plus order-$10$ and order-$22$ marked controls with $30$ and $132$ maps, confirming unique companion extension along marked axes whose images are rotations, and $p^2$ base maps with multiple extensions along a meridional axis), and exhaustive enumeration confirming the $4$ extensions ($1$ factored and $3$ non-factored, including $v=(1\;4\;2)$) of the $\mathrm{BS}(1,2)\to S_4$ representation across the braid-group amalgamation $a=u=(1\;2\;3)$ in Remark~\ref{rem:extension-counterexample} (as well as $12$ total vs.\ $6$ cyclic $S_3$ maps of the trefoil group). For reproducibility, write capitals for inverses. The first two models use $(\mu,\eta)=(a,bA)$ in $\langle a,b\mid aba=bab\rangle$ and $(t,a)$ in $\mathrm{BS}(1,2)$. The last two use $\langle a,b\mid \mathtt{BBBAAbaBABa}=1\rangle$ with $(\mathtt{BBABBAba},\mathtt{abbbb})$, and $\langle a,b,c\mid waw^{-1}=b,\,vcv^{-1}=b\rangle$ with $w=\mathtt{BAbacbCAcB}$, $v=\mathtt{babCacBCABa}$ and $(\mathtt{bCbcB},\mathtt{aB})$. These are word tests only.
\item \emph{Twist-spin fiber groups and $\SL_2(\F_5)$ perfection/involution counts.} Direct verification on $G_p=\langle u,x\mid x^p=1,\,uxu^{-1}=x^{-1}\rangle$ for $p\in\{3,5,7,11\}$ that $|\Hom(G_p,D_{2p})|=p+p^2$ (with $p(p-1)$ noncyclic maps, all sending $u$ to reflections, and with $x=1$ whenever $u=1$), whereas the even-order control $m=4$ leaves nontrivial torsion after killing $u$, and exhaustive matrix enumeration of $I^*=\SL_2(\F_5)$ confirming $|I^*|=120$, unique order-$2$ element $-I_2=\mathrm{diag}(4,4)\pmod 5$, and commutator subgroup $\lbrack I^*,I^*\rbrack=I^*$ of size $120$.
\item \emph{Kleene filtering truth table and exact rational division-free face operator.} Exhaustive verification of the three-variable self-referential truth table in Lemma~\ref{lem:kleene-filter} (confirming $(h,k,\mathrm{bad})\in\{(0,0,0),(1,1,0)\}$ and failure when the bad-event branch is omitted), and exact \texttt{Fraction}-arithmetic verification of the division-free affine face-extension formula~\eqref{eq:face-extension} across every nonempty face $I\subseteq\{0,\dots,d\}$, every intersecting or disjoint face $J\subseteq\{0,\dots,d\}$, and rational barycentric test lattices of denominator four, using $h(y)=\sum_i((i+2)y_i+(2i+1)y_i^2)+\sum_{i<j}(i+1)(j+3)y_i y_j$ with indices starting at zero, in dimensions $d\in\{1,2,3,4\}$ ($19{,}571$ test cases, counting restriction, range and subface loops), confirming $y^{(i)}(x)\in\Delta_I$ on $\Delta^d$, $(E_I h)|_{\Delta_I}=h$, $(E_I h)|_{\Delta_J}=E_{I\cap J}(h|_{\Delta_{I\cap J}})$, and $(E_I h)|_{\Delta_J}=0$ whenever $I\cap J=\varnothing$.
\end{enumerate}

\emph{Boundary of formal proof evidence.} None of the four-dimensional topological constructions, the Bass--Serre least-free-factor recovery theorem (Theorem~\ref{thm:recovery-main}), the two infinite Alexander-one slice-disk families (Theorems~\ref{thm:prime-family} and~\ref{thm:icosahedral-family}), the triad-duality local-coefficient contraction (Lemma~\ref{lem:coeff-comparison}), or the conditional recognition reduction (Theorem~\ref{thm:conditional-recognition}) has been formalized in Lean~4. Within the broader research project's Lean~\texttt{4.34.1} development (\texttt{Frontier.SliceAndBraid}), the purely algebraic finite-quotient step of Lemma~\ref{lem:baumslag-blindness} for the abstract one-relator group~\eqref{eq:baumslag-group} (\texttt{Proofs.baumslagGersten\_finiteQuotient\_cyclic}, proving that every homomorphism from~\eqref{eq:baumslag-group} to a finite group kills $a$ and has cyclic image generated by $t$) is recorded as machine-checked. Mal'cev linear residual finiteness and the satellite group topology remain paper proofs. Separate Lean~\texttt{4.37.1} undecidability packages in the project study welded Gauss diagrams, closed knotted ribbon tori or split ribbon torus links in $S^4$, and meridian words inside a fixed two-knot group. None of those packages formalizes proper slice disks in $B^4$ with a fixed classical knot boundary in $S^3$ or certifies Hypothesis~\ref{hyp:ES}. Reproducible build and check scripts accompany the private review record outside the manuscript source archive.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}